%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[left=24.8mm,right=24.8mm,top=25.2mm,bottom=25.3mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\pdftrailerid{}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs}
\usepackage{microtype,xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{000000}
\definecolor{sea}{HTML}{242424}
\definecolor{rust}{HTML}{666666}
\definecolor{quiet}{HTML}{494949}
\definecolor{hair}{HTML}{AAAAAA}
\usepackage[unicode=true,bookmarksopen=true,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdftitle={Shared-label prices in the asymptotic spectrum of tensors},pdfauthor={Mack Grenfell},pdfsubject={Asymptotic tensor inequalities and metric trees},pdfkeywords={Asymptotic spectrum of tensors, real trees, shared labels, spectral gluing, CAT(0)}]{hyperref}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.25ex plus -1ex minus -.2ex}{1.9ex plus .2ex}%
  {\normalfont\Large\bfseries\color{sea}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.8ex plus -.8ex minus -.2ex}{1.25ex plus .2ex}%
  {\normalfont\large\bfseries\color{sea}}}
\renewcommand\@makecaption[2]{%
  \vskip\abovecaptionskip
  {\small\noindent\textbf{#1.}\enspace #2\par}%
  \vskip\belowcaptionskip}
\makeatother
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{sea}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\R}{\mathbb R}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal A}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\eps}{\varepsilon}
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\thull}{\operatorname{hull}}

\newcommand{\one}{\mathbf 1}
\newcommand{\lab}[1]{\langle #1\rangle}
\newcommand{\Mref}{\textup{M}}
\newcommand{\Eref}{\textup{E}}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\ii}{\mathrm i}

\begin{document}\color{ink}
\thispagestyle{plain}
\begingroup
\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Shared-label prices in the\\asymptotic spectrum of tensors\par}
\vspace{5pt}
{\color{sea}\large Tree minima, point gluing and the four-site boundary\par}
\vspace{7pt}
{\large Mack Grenfell\hfill{\color{quiet}\normalsize 16 December 2026}\par}
\endgroup\vspace{11pt}

\noindent\begingroup\small\textbf{Abstract.}
Fix the prices of the two-party wires in the asymptotic spectrum of
tensors. Suppose the wire distances form a finite tree metric, allowing
internal and repeated marks. Over any field the price of a bit shared by all parties ranges from twice the maximum expected distance between
two independent samples from one distribution to the length of the
spanned tree. One compatible system on each real
tree attains the lower bound on every finite subset. Conversely,
in every geodesic spectral space other than a real tree the ratio of
price to lower bound has supremum at least $9/8$ on triples, even
at arbitrarily small scales. We give the sharp constant for every cardinality.
Using OpenAI's compression implication, we deduce motion of
minimizing sites from one failed product test.
Independently of this step, we show how to glue spectral spaces at
a point while preserving all local tensor prices, and characterize
four-site tables attaining the half-tour bound.\par\endgroup

\input{introduction}
\input{rules}
\input{gap}
\input{trees}
\input{gluing}
\input{faces}
\input{range}
\input{overlap}
\input{anchors}
\input{cycles}
\input{four}
\input{conversion}
\clearpage
\phantomsection\pdfbookmark[1]{Dependencies and verification}{verification}
\begingroup\small
\input{verification}
\endgroup
\phantomsection\pdfbookmark[1]{References}{references}
\begingroup
\renewcommand{\markboth}[2]{}

\input{references}
\endgroup
\end{document}

%% file: introduction.tex
\section{One label at fixed wire prices}\label{sec:which}

Three sites at pairwise distance one can share a bit at price $4/3$
on a tripod or $3/2$ in the plane. For $m\ge2$ sites at unit distance the two
extremes are $2(1-1/m)$ and $m/2$. Can a single spectral point realize
the lower extreme on the full set and on every subset at once?
We prove this for every tree metric, with no symmetry assumption on
the sites.

Fix a finite party set $V$ with $|V|\ge2$. For nonempty $S\subseteq V$ put
\[
 B_S=\bigotimes_{i\in S}e_0+\bigotimes_{i\in S}e_1
\]
with trivial factors at the other parties. A \emph{wire} is a two-party label.
At a spectral point $\phi$ for tensor restriction over a field $k$, with scale $s>0$, put
\[
 \delta(S)=s\log_2\phi(B_S),\qquad d_{ij}=\delta(\{i,j\}).
\]
We set $\delta(\varnothing)=0$. A singleton costs zero, $d$ is a pseudometric and $\delta(V)=s$. A normalized profile has $s=1$.
For nonempty $S$ define
\begin{equation}\label{eq:C}
 Q_d(p)=2\sum_{i,j\in S}p_i p_jd_{ij},\qquad
 C_d(S)=\max_{p\in\Delta(S)}Q_d(p),\qquad
 L_d(S)=\tfrac12\min_{\text{tours of }S}\ell(\text{tour}).
\end{equation}
Here $\Delta(S)$ is the probability simplex, and $\ell$ counts all successive distances in a cyclic order including the return edge. For two sites it counts their distance twice. Both bounds are zero on at most one site. We omit the subscript $d$ when clear. Every price profile satisfies
\begin{equation}\label{eq:sandwich}
                          C(S)\le\delta(S)\le L(S)
\end{equation}
by Zhou's mass inequality and a tour bound (\S\ref{sec:rules}).

\begin{theorem}[Simultaneous minimum]\label{th:tree}
For any field $k$ and real tree $T$ there is a compatible spectral price system over $k$ with wire distances $d_T$ and
\[
                          \delta(S)=C_{d_T}(S)
\]
for every nonempty finite $S\subset T$.
\end{theorem}

A real tree is a geodesic space in which all triangles are tripods,
possibly degenerate. Compatibility means agreement on \emph{all}
tensor prices across finite lists, grouping repeated sites. The
scale on each list is its full label price, which may vary from
list to list.

\begin{theorem}[Sharp converse]\label{th:gap}
Let $X$ be a geodesic spectral space with at least two points. For $m\in\{3,4,\ldots\}\cup\{\infty\}$ put
\[
 \rho_m(X)=\sup_{\substack{S\subset X\ \mathrm{finite}\\2\le |S|\le m}}
       \frac{\delta(S)}{C(S)},\qquad
 R_m=\frac{m^2}{2}\sin^2\frac{\pi}{2m},\qquad R_\infty=\frac{\pi^2}{8}.
\]
If $X$ is not a real tree then $\rho_m(X)\ge R_m$, even restricting to arbitrarily small diameters. The Euclidean plane gives equality for every $m$.
\end{theorem}

Thus a geodesic space with at least two points admits a system with $\rho_m<R_m$ for some $m$ if and only if it is a real tree. For triples the threshold is $9/8$. This criterion concerns the entire geodesic space. Testing only the original parties of a finite placement is a different question.

\begin{theorem}[Tree interval]\label{th:interval}
Let $d$ be a nonzero tree pseudometric on a finite set $V$, with arbitrary nonnegative real edge lengths and with internal or repeated marks allowed. Over every field the possible scaled prices of $B_V$ at this table form exactly
\begin{equation}\label{eq:interval}
                              [C(V),L(V)] .
\end{equation}
Here $L(S)$ equals the length of the subtree spanned by $S$. In particular $d$ is a normalized wire table exactly when $C(V)\le1\le L(V)$. For each nonempty closed connected subtree $K\subseteq \thull(V)$, nearest-point projection $\pi_K$ gives an attainable joint profile
\begin{equation}\label{eq:core}
                 \delta_K(S)=C(\pi_K S)+L(S)-L(\pi_K S).
\end{equation}
\end{theorem}
\begin{figure}[ht]
\centering\input{core}
\caption{The five tips are marked. Each of the six edges has length one. Heavy lines or a single dot mark the core $K$. In the middle drawing the projected span is a tripod with arms $2,1,1$, and two unit edges are charged outside it.}
\label{fig:core}
\end{figure}

For $m\ge2$ equidistant sites the normalized common wire price $x$ ranges over
\[
                    \frac2m\le x\le\frac{m}{2(m-1)}.
\]
Indeed $L=mx/2$ and $C=2x(1-1/m)$ by uniform mass. The necessary bounds are in \cite[eq.~(27), p.~86]{Zhou}. The right endpoint gives the largest possible minimum separation of any $m$ normalized sites, since uniform mass bounds this separation even without a tree.

\newpage
\para{Several prices at once.}
For groups spanning edge-disjoint subtrees, the prices vary independently. Each loss from the local maximum is subtracted from the largest possible full price (Theorem~\ref{th:packing}). For two triples on a real tree there is an exact test. Their prices vary independently if and only if the two spans share no tripod with three positive arms (Theorem~\ref{th:overlap}). The tree here includes its junctions.

\para{The upper boundary.}
We prove an interpolation theorem for two spectral points grouping opposite sides of a partition (Theorem~\ref{thm:opposite}). It lets us join two spaces at a point while preserving every local tensor price. For shared labels the projected local costs add. Equality in the corresponding cost bound characterizes a whole section of the profile region (Theorem~\ref{thm:section}).
On four sites the maximum $L(V)$ is attainable exactly for tables admitting a $\cat$ embedding (Theorem~\ref{thm:four}). On any number of planar sites with at least four extreme points the entire profile is forced, so even one interior mark prevents saturation (Theorem~\ref{thm:planar}). In the convex hull of profiles the equality face for a given tour is a simplex of cuts, with an explicit stability bound for the wires (Theorem~\ref{th:tour}).

\para{Relation to previous work.}
Zhou \cite[Problem~8.2, p.~148]{Zhou} asks which higher-order edge and set weights are realizable. Here we characterize normalized tree tables and construct their
simultaneous minimum profiles. The general realization problem for
set prices at fixed distances remains open.
Zhou's Theorem~3.24 (p.~61) characterizes tree hulls via format capacities at a fixed spectral point. His Theorem~4.19 (p.~74) already gives the full three-site wire region. The classification in \cite[Theorem~A, p.~3]{Ald} identifies the scaled
wire metrics of the laminar quantum extensions with the tree cone. The issue here
is how small the shared price can be \emph{at fixed distances}. Vrana and Zuiddam \cite[Corollary~4.15, p.~37]{VZ} already supply the terminal-edge operation that suffices for \eqref{eq:core}. We extend their reverse monotonicity argument to arbitrary irreducible group actions and use it on the two opposite groupings.

For nonnegative graph weights, Wang, Cao, Li and Gao
\cite[Theorem~4, p.~9]{Wang} show that even sums of two tree metrics
satisfying the mass bound cannot improve on three-block optimizers. Tomar \cite[Proposition~8.4 and Lemma~8.5]{Tomar} compares the
graph objective with the optimized mass bound in $\cat$ spaces and
constructs extremizing tripods for the three-block bound.
Section~\ref{sec:applications} treats signed comparisons and overlapping
supplies. In one six-party example a single full label per copy
suffices after any merger of parties. With the parties separate
the exact rate is $25/24$ (Proposition~\ref{pr:tests} and the preceding calculation).

\para{Proof and dependencies.}
Section~\ref{sec:gap} proves the obstruction by finding planar sectors
at small scales. The reverse direction starts with the failure of a
single-opening price extension in \S\ref{sec:disk}. The compression
implication of \cite{Mcode} and the list lower bound force a finite
witness. Cycling its restriction gives the displacement bound
\eqref{eq:displace} without a matrix exponent hypothesis. On the resulting disk we keep
one maximizing distribution fixed while moving the sites. At a
branch level, a separate collision for each tied pair restores the
slope lost at that level. A finite sequence of slope comparisons
then proves the minimum. Section~\ref{sec:simult} transfers the
finite evaluations to every field. The gluing and four-site results
use no such motion and can be read after \S\ref{sec:rules} and Lemma~\ref{lem:patch}.

%% file: core.tex
\begin{tikzpicture}[x=1pt,y=1pt,line cap=round,line join=round,
 endpoint/.style={circle,fill=ink,draw=white,inner sep=2.1pt},
 hot/.style={sea,line width=2.5pt},cold/.style={quiet,line width=1.05pt}]
 \foreach \s/\kind/\titletext/\cost in {0/0/{Whole span}/{46/11},145/1/{Intermediate core}/{28/5},290/2/{One point}/{6}}{
  \begin{scope}[shift={(\s,0)}]
   \coordinate (a) at (10,83); \coordinate (b) at (18,25);
   \coordinate (p) at (45,54); \coordinate (q) at (79,54);
   \coordinate (c) at (101,91); \coordinate (d) at (121,56);
   \coordinate (e) at (98,23);
   \draw[cold] (a)--(p)--(b) (p)--(q)--(c) (d)--(q)--(e);
   \ifcase\kind
      \draw[hot] (a)--(p)--(b) (p)--(q)--(c) (d)--(q)--(e);
   \or
      \draw[hot] (b)--(p)--(q)--(c) (q)--(e);
      \foreach \v in {p,q} \fill[sea] (\v) circle(2.9);
   \or \fill[sea] (p) circle(3.9);
   \fi
   \foreach \v in {a,b,c,d,e} \node[endpoint] at (\v) {};
   \node[text=quiet,font=\small] at (65,1) {\titletext};
   \node[text=sea,font=\small] at (65,-14) {$\delta_K(V)=\cost$};
  \end{scope}
 }
\end{tikzpicture}

%% file: rules.tex
\section{Working with spectral prices}\label{sec:rules}
\subsection{Normalization and operations}

All tensors have finite-dimensional legs. We write $T\preceq U$
if one linear map on each leg of $U$ gives $T$. A spectral point on $m\ge2$ parties assigns a nonnegative real number to each tensor over $k$. It takes the scalar unit to one and zero to zero. It is additive under local direct sum, multiplicative under the partywise tensor product and monotone under restriction by linear maps on individual parties. The logarithm of a nonzero value multiplied by a positive scale is its price. Products always group corresponding legs. Grouping parties is a semiring map up to zero padding. Thus a price system on a list also prices tensors with several legs at the same site.

We use compatible prices as in \cite[\S\S2--4]{E} and \cite[\S3]{Zhou}. On each finite list the prices are scaled log spectral values, with the convention of zero prices on nonzero tensors when the scale vanishes. On overlapping lists they agree where both are defined. On a finite set of parties the normalized spectrum is compact for pointwise convergence. Each value is bounded by ordinary rank and the defining axioms are closed. On any sublist of positive diameter the scale is its shared-bit price, by subset normalization \cite[Lemma~2.32, p.~38]{Zhou}. Compactness also holds for scales in a fixed closed bounded interval including zero.

A metric space with such a compatible system inducing its metric is
a \emph{spectral space}. Unless an extension is explicitly specified,
a statement about a wire table prescribes only the marked distances.

A $q$-valued shared label costs $\delta(S)\log_2 q$. Indeed the value is nondecreasing and multiplicative in $q$, so compare large powers to powers of two. Moving a tensor leg of dimension $q$ through a distance $r$ changes its price by at most $r\log_2 q$, using a wire in each direction. This also justifies grouping at zero distance. Binary wires define a pseudometric. A label at a repeated site need be paid for only once, by local copying and deletion. Moving one site through distance $r$ changes the price of a label by at most $r$, by transporting a bit in either direction. In particular, sites at distances $r_i$ from a common point have shared price at most $\sum_i r_i$. Prices are jointly convex under geodesic interpolation in the spectral extensions of \cite[\S\S3--4]{E} and \cite[\S5]{M}. Thus adjoining a site along the segment between two existing sites leaves the shared price unchanged. Interpolate an extra copy between the two endpoints and use deletion for the reverse inequality.

Zhou's bound \cite[Lemma~3.2, pp.~48--49]{Zhou} takes the form
\begin{equation}\label{eq:zhou}
                 \delta(S)\ \ge\ 4\sum_{i<j \text{ in } S}p_ip_jd_{ij}
                 \qquad(p\in\Delta(S)).
\end{equation}
It holds on each spectral extension used below, including at zero scale.
Two inequalities from
\cite[Lemmas~3.7 and 3.9, pp.~52--53]{Zhou} will be used throughout.
For intersecting $U,W$ the first is
\begin{equation}\label{eq:submod}
     \delta(U\cup W)+\delta(U\cap W)\le\delta(U)+\delta(W).
\end{equation}
The second gives the triangle bound
\begin{equation}\label{eq:triple}
           2\delta(\{x,y,z\})\le d(x,y)+d(y,z)+d(z,x).
\end{equation}
The first follows from the shared-label copying inequality
\cite[Proposition~5.2]{E}. The second follows by testing
the asymptotic subrank of the binary triangle graph tensor.
Both hold at every scale. Monotonicity under inclusion follows by
deleting label copies.

For a finite list $S$, these two inequalities also give the tour bound. For every cyclic order $i_1,\ldots,i_r$ of its labels with $r\ge2$,
\begin{equation}\label{eq:tour}
                 2\delta(S)\le\sum_{j=1}^r d_{i_j i_{j+1}},
                 \qquad i_{r+1}=i_1.
\end{equation}
Indeed, triangulate the cyclic order from one vertex and add one triangle at a time. The subtracted common-edge prices cancel all the interior chords. A pair gives equality.

%% file: gap.tex
\section{What prevents simultaneous minima?}\label{sec:gap}

We use two facts from OpenAI's Euclidean paper \cite{E}, denoted by \Eref. A spectral system extends with its prices to a complete geodesic $\cat$ system (\Eref, Corollary~3.4 and Theorem~4.3). Pointed ultralimits with rescaled distances and prices carry compatible spectral prices (\Eref, \S2.3). On each bounded finite configuration the latter assertion comes from compactness after normalizing by its full price. If the limiting diameter is zero, transport gives zero prices.

\begin{lemma}[Planar patches]\label{lem:patch}
Suppose a convex subset of the Euclidean plane with nonempty interior embeds isometrically in a spectral space. Every nonempty finite subset of the patch has label price half the perimeter of its convex hull, counting a segment twice.
\end{lemma}
\begin{proof}
Work in a complete geodesic extension. The embedded straight segments are geodesics. By inserting points in the convex hull for free and using the boundary tour on the extreme vertices, we get the upper bound.

For the reverse inequality choose an interior point as origin. For $0<t<1$ contract all sites of $S$ about this origin. Joint convexity gives $\delta(tS)/t\le\delta(S)$. In a pointed ultralimit with prices divided by $t$ as $t\downarrow0$, every $v\in\R^2$ is represented by $tv$ for all sufficiently small $t$. This gives an entire isometric plane. Its label price on $S$ is the mean width by \Eref, Theorem~5.3, pp.~25--27, hence half the hull perimeter. This proves the lower bound.
\end{proof}

We need a comparison in the other direction between perimeter and optimized distance. In the notation of Finch \cite[\S2.2 and Proposition~3.4]{Finch}, $C/2$ is the maximal energy $M^+$ for a probability measure. The value for regular polygons is known. We give the sharp inequality for a fixed number of vertices.

\begin{proposition}[Polygon inequality]\label{prop:polygon}
Let $x_1,\ldots,x_m$ be the successive extreme vertices of a planar convex polygon of perimeter $P$. Let $\theta_j$ be its exterior turning angles. Then
\begin{equation}\label{eq:polygon}
 C(\{x_j\})\ \ge\
     \frac{P}{\bigl(\sum_j\sin(\theta_j/4)\bigr)^2}
       \ \ge\ \frac{P}{m^2\sin^2(\pi/(2m))}.
\end{equation}
Equality between the two extremes holds exactly for regular polygons.
\end{proposition}

\begin{proof}
Identify the oriented plane with $\mathbb C$. List vertices counterclockwise, and write $\phi_j$ for the lifted argument of the outward unit normal to the edge $x_jx_{j+1}$. Thus $\phi_m=\phi_0+2\pi$ and $\theta_j=\phi_j-\phi_{j-1}$. Set
\[
 \alpha_j=(\phi_{j-1}+\phi_j)/2,\qquad
 n_j=e^{\ii\alpha_j},\qquad w_j=\sin(\theta_j/4).
\]
For $j\ne l$ let $v_{jl}$ be the unit vector in the direction $n_j-n_l$, and let $v_{jj}=0$. We claim
\begin{equation}\label{eq:tel}
       \sum_l w_l v_{jl}=\cos(\theta_j/4)n_j .
\end{equation}
Indeed $v_{jl}=\operatorname{sgn}(j-l)\,\ii\,e^{\ii(\alpha_j+\alpha_l)/2}$. The two sums on either side of $j$ telescope separately since
\[
    2\ii w_l e^{\ii\alpha_l/2}
             = e^{\ii\phi_l/2}-e^{\ii\phi_{l-1}/2},
       \qquad e^{\ii\phi_m/2}=-e^{\ii\phi_0/2}.
\]
The remaining factor is $(e^{\ii\phi_{j-1}/2}+e^{\ii\phi_j/2})/2$ times $e^{\ii\alpha_j/2}$, proving \eqref{eq:tel}.

Project each chord onto its chosen direction. By antisymmetry,
\begin{align*}
 \sum_{j,l}w_j w_l |x_j-x_l|
 &\ge \sum_{j,l}w_jw_l\langle x_j-x_l,v_{jl}\rangle\\
 &=\sum_j\sin(\theta_j/2)\langle x_j,n_j\rangle
   =P/2.
\end{align*}
For the last step the incoming unit tangent minus the outgoing one is $2\sin(\theta_j/2)n_j$. Summing its scalar products with $x_j$ gives the perimeter. Take $p_j=w_j/\sum_lw_l$ in \eqref{eq:C} and use concavity of sine to get \eqref{eq:polygon}.

Equality forces equal exterior angles by strict concavity and each $x_j-x_l$ to be a positive multiple of $n_j-n_l$. On any triple the latter vectors have just one linear dependence up to scale, so the three multiples agree. Thus the two polygons differ by translation and positive scaling. Conversely for a regular polygon the projections are exact and the uniform distribution maximizes $Q$. Indeed Euclidean distance is a positive integral of cut distances, by projecting onto a uniform direction and integrating threshold cuts. Each cut gives a concave quadratic $4w(1-w)$ in its side mass $w$. Averaging over cyclic rotations therefore proves optimality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:gap}]
On the plane use Lemma~\ref{lem:patch} and Proposition~\ref{prop:polygon} on the extreme points. Adding other sites cannot decrease $C$. Collinear sets have ratio one, and $m\sin(\pi/(2m))$ increases to $\pi/2$. Regular polygons give equality for finite $m$ and the limiting supremum for $m=\infty$.

Now suppose $X$ has a triangle with vertices $x,y,z$ that is not a tripod. In the complete $\cat$ extension, $X$ is geodesically convex by uniqueness of geodesics. Choose $xy$ to be a longest side and let $p$ be the nearest point of $[x,y]$ to $z$. It lies in the interior. Indeed if $p=x$, the squared-distance comparison at $[x,y]_t$ and minimality at $x$ imply $d(y,z)^2\ge d(x,z)^2+d(x,y)^2$ on taking $t\downarrow0$. This contradicts the choice of side, and the other endpoint is similar. Also $z\ne p$. At least one of the paths $x,p,z$ and $y,p,z$ has strict triangle inequality, say the first.

Let $a,b$ be unit-speed segments from $p$ to $x,z$. For sufficiently small $r>0$ we have
\[
 1\le \frac{d(a(r),b(r))}{r}\le 2 .
\]
The lower bound follows from $d(a(r),z)\ge d(p,z)$ by subtraction. The quotient is nondecreasing by convexity. Its limit $c$ at zero is strictly less than two. Otherwise the two short segments concatenate geodesically, and so do the original ones, since a local geodesic in a $\cat$ space is a geodesic \cite[II.1, Proposition~1.4]{BH}.

Rescale about $p$ by integers tending to infinity and take a pointed ultralimit. The two resulting rays have equal-time distances $cr$. By the sector argument in \Eref, p.~21, immediately before Lemma~4.4, they span a Euclidean sector. Indeed the point a fraction $v/(u+v)$ along the chord at time $u+v$ gives an affine parametrization by $u,v\ge0$, with a Euclidean seminorm as pullback distance. Unit speeds and $0<c<2$ make it nondegenerate.

Put a regular $m$-gon inside this sector for finite $m$. Its prices have the asserted ratio by Lemma~\ref{lem:patch}. Its vertices are represented by points of $X$ since only geodesic interpolation of points in $X$ was used, even if the ambient extension was needed for completeness. Rescaled distances and label prices converge along the ultrafilter. The functional $C$ is continuous by compactness of the simplex and positive on this polygon. Thus the ratios are approximated on configurations of arbitrarily small diameter in $X$. Taking the supremum over finite $m$ proves the last case.
\end{proof}

%% file: trees.tex
\section{Obtaining the valued disk}\label{sec:disk}
\subsection{A finite obstruction to simultaneous pricing}\label{sec:motion}

Write \Mref\ for the 24 November 2026 version of \cite{M}. We need a
nonconstant family of sites satisfying the disk comparisons of \Mref,
\S7. Theorem~7.1 there runs in the other direction, from such a family
to a rank lower bound. We extract the family from a finite failure of
simultaneous pricing. This uses the compression implication in
\cite{Mcode} and the pinning method in the proof of \Mref,
Theorem~12.1. We give the argument since the latter theorem assumes
a strict saving in square multiplication that is unavailable here.

Fix a prime $p$, put $F=\F_p$ and $k=\overline F$. Consider the
following assertion over $k$, called \texttt{Prices.SharedPrice}
in \cite{Mcode}. Take a spectral point $f$ on a nonempty finite base
$S$, one extra party (the \emph{opening}), polynomial tensor families
$U_i(s)$ on this enlarged list, bounds $b_i\in\R$ and a finite
exceptional set $B\subset k$. Write $\operatorname{pad}$ for adding a
trivial leg. Suppose that for every finite list, with repetitions,
every $s\in k\setminus B$ and every base tensor $T$,
\begin{equation}\label{eq:sharedtest}
 \operatorname{pad}(T)\preceq\bigotimes_{j=1}^q U_{i_j}(s)
     \quad\Longrightarrow\quad f(T)\le\prod_{j=1}^q b_{i_j}.
\end{equation}
The assertion is that one spectral point extending $f$ prices
$U_i(s)$ at value at most $b_i$ for all $i$ and all $s\in k\setminus B$.
The index set may be infinite. The source uses monotone unital
semiring maps to $\R$, necessarily nonnegative. There is no such map
on a one-party base, where the unit is equivalent to its double.

\para{Why the assertion fails.}
The input from \cite{Mcode} is
\texttt{compresses\_of\_shared\_price}. For a finite field $F$ it
takes just the assertion over $\overline F$ and yields compression
over $F$. Its specialization \texttt{Compresses.lists} applies to
the same predicate $\texttt{Realizes}\ F$ as the initial networks
(\texttt{seed}) and the lower bound (\texttt{BatchDescent.manyList}).
These conclusions contradict one another by \texttt{incompatible}.
We use neither the numerical matrix exponent nor the strict saving
assumed in \Mref, Theorem~2.1.

To check the batch range, fix the word length throughout the iteration. For lists
of $2^w$ words of $2w$ bits put $n=2w\,2^w$ and
$h=\lceil\log_2 n\rceil\sim w$. Write $y=m/(tn)$ for the size per
input bit of a size-$m$ network testing distinctness on $t$ independent lists.
The seed has $t=1$ and $y=O(w^2)$. For some $\sigma>0$ the lower
bound requires $3y>w^\sigma$ whenever $1\le t\le n$, for large $w$.
Fix $0<\eta<\sigma$. Compression gives a $\alpha>0$ and, for any
fixed $\kappa>0$ and all large $w$, the step
\[
 m\le n^{21/20}\quad\Longrightarrow\quad
 t'=dt,\qquad 1\le d\le n^\kappa,\qquad
 y'\le h^{-\alpha}y+h^\eta .
\]
Choose an integer $J>2/\alpha$ and $\kappa=1/(40J)$. Through $J$
steps, induction gives $t\le n^{1/40}$ and $y=O(w^2+w^\eta)$,
so $m=tny\le n^{21/20}$ throughout. Yet
$y_J=O(h^{-J\alpha}w^2+h^\eta)=o(w^\sigma)$, a contradiction.
This is the argument of \Mref, \S2.2 with the list bounds of
\cite{Mcode}.

\para{A finite witness.}
Apply \texttt{Tensor.extension\_iff} of \cite{Mcode} to the family
indexed by \emph{pairs} $(i,x)$ with $x\notin B$. It says that the
extension exists exactly when all finite product tests hold with
the arguments chosen independently. Thus for some data satisfying
\eqref{eq:sharedtest} there are $q\ge2$, indices $i_j$, allowed
$x_j$ and fixed local maps over $k$ giving
\begin{equation}\label{eq:witness}
 \operatorname{pad}(T)\preceq\bigotimes_{j=1}^q U_{i_j}(x_j),
 \qquad f(T)>C:=\prod_{j=1}^q b_{i_j}.
\end{equation}
Here the order on mutual restriction classes is exact restriction,
so we may choose the maps once on the displayed representatives.
The empty list cannot fail and a single factor is covered by
\eqref{eq:sharedtest}. Testing zero gives $b_i\ge0$. Hence $T\ne0$
and each selected factor is nonzero at its $x_j$. Testing the unit
there gives $b_{i_j}\ge1$. Put
\[
    W(s)=\bigotimes_{j=1}^q U_{i_j}(s),\qquad
    \gamma=\ln f(T)-\ln C>0 .
\]
This is a nonzero polynomial family with one opening of dimension $N$.
Indeed each factor has a nonzero polynomial entry and their product
is an entry of $W$.

\subsection{From the finite obstruction to motion}

Use the units of \Mref, \S3.1, with scale one. Thus $H=\ln f$ on
nonzero tensors, $H(0)=-\infty$, and the price of a wire of size $N$
is its distance times $\ln N$. Dividing a binary label price by
$\ln 2$ recovers our convention. For an ordinary or valued price
$\lambda$, the assisted cost $\beta_\lambda(A)$ is the supremum of
the prices of closed powers $A^{\otimes h}$ divided by $h$, $h\ge1$.
A closure applies a single integral covector to the entire power at
each opening. All covectors are allowed in the ordinary case.

\begin{lemma}[Motion]\label{lem:motion}
Over $k=\overline{\F}_p$ there exists a family satisfying conditions
1--3 of \Mref, \S7, p.~25. One polynomial objective with a single
pinned opening suffices.
\end{lemma}
\begin{proof}
Take an uncountable set $\mathcal U$ of indeterminates and a further
indeterminate $s$. A fresh variable is one absent from the finite data
in use. Set
\[
 K_0=\operatorname{Frac}\bigl(k(\mathcal U)[t^\Q]\bigr),\quad
 \mathfrak m=\{z\in K_0:\nu(z)>0\},\quad E=k(\mathcal U,s),
\]
where $\nu$ is the lowest-exponent valuation. Use the generic
extension $H_E$ of $H$ defined by the supremum over scalar
specializations, then its Gauss lift $\lambda$ on $K_0(s)$
(\Mref, \S6). In particular $s$ occurs in no shift $z\in\mathfrak m$.

\para{Common arguments.}
At any allowed $x$, a closure of $W(x)^{\otimes h}$ is a restriction
to a padded tensor. Repeating the list $h$ times in
\eqref{eq:sharedtest} bounds its price by $h\ln C$. For each fixed
power and closing covector over $k$, this bound holds at the excluded
scalars as well, by Zariski closedness of the price sublevel set
(\Mref, \S3) and density of $k\setminus B$. Thus \Mref, Lemma~6.2,
applied to the \emph{assisted} cost with fresh residue variable $s$,
gives
\begin{equation}\label{eq:common}
 \beta_\lambda(W(s+z))=\beta_\lambda(W(s))
    =\sup_{x\in k}\beta_H(W(x))\le\ln C .
\end{equation}
Here translation is by an integral element independent of $s$.
For the equality at constant arguments, the lemma reduces integral
closures to constant ones by grid interpolation of powers, and
$\lambda$ agrees with $H$ on $k$. In particular one need not
specialize a varying rational covector at an exceptional argument.

\para{Pinning.}
Fix a base anchor $o$. At the opening multiply $W(s+z)^{\otimes M}$
by the pin tensor of \Mref, Lemma~5.3, the direct sum of the unit
and the binary wire to $o$. Call the objective $V_z$. Its penalty
is $\ln(1+2^{d(o,x)})$ at a site $x$. Since $0\le d(o,x)\le1$,
this lies in $[\ln 2,\ln 3]$.
Translation as in \eqref{eq:common} makes $b=\beta_\lambda(V_z)$
independent of $z$. By \Mref, Theorem~5.1, we can minimize the
unpenalized factor first, so $b\le M\ln C+\ln 3$.

Lemma~5.3 realizes the minimizing sites $x_z$ in one ordinary spectral
space over $k$, with a common valued minimizing extension for each
finite list. At $x_z$ the valued price of $W(s+z)$ is at most
$(b-\ln 2)/M\le\ln C+\ln(3/2)/M$. For a nonzero test tensor $A$ over $k$ at
$x_{z_1},\ldots,x_{z_m}$ its ordinary price is
\begin{equation}\label{eq:pin}
 \lim_{n\to\infty}\left[
 \beta_\lambda\left(\left(\bigotimes_{j=1}^m V_{z_j}\right)^{\otimes n}
                   \otimes A\right)-nmb\right].
\end{equation}
The openings here are separate. Equal parameters give sites at
distance zero by the strict midpoint estimate (\Mref, (5.6)).

\para{A displacement bound.}
Keep the maps of \eqref{eq:witness} fixed and vary their input
arguments, writing $T(y_1,\ldots,y_q)$ for the resulting base tensor.
Set $u_1=0$, take distinct $u_2,\ldots,u_q\in\mathcal U$ and
read subscripts cyclically. Form the closed polynomial tensor
\[
 P(v)=\bigotimes_{j=0}^{q-1}
         T(s+vu_{1+j},\ldots,s+vu_{q+j}).
\]
It is a restriction of $\bigotimes_{j=1}^q W(s+vu_j)$ with the
openings grouped. Indeed each factor type, counted by its position
in the list, is used once at each argument. Permute the local factors
and apply the fixed maps to each row of this cyclic array. The maps
are over $k$, hence integral. In a given row at $v=1$, say
$u_{i+j}=0$. Set $s=x_i$ and $u_{l+j}=x_l-x_i$ for $l\ne i$.
This recovers $T$ even if arguments repeat. Taking generic prices
row by row and using product additivity gives
\[
                \lambda(P(1))=H_E(P(1))\ge q\ln f(T).
\]
This argument does not require one specialization attaining the
lower bounds on all rows.

Let $r>0$ be rational, $w$ fresh and $z_j=t^r w u_j\in\mathfrak m$.
The outer growth bound of \Mref, Lemma~6.2, applied to
$c\mapsto P(t^r c)$ with outer length $r$, gives
\[
 q\ln f(T)\le\lambda(P(1))\le\lambda(P(w))
          \le\lambda(P(t^r w))+r\deg P .
\]
Indeed $w$ is generic for $P$ on the unit disk, and the outer
argument $t^{-r}w$ for the rescaled polynomial gives $P(w)$.
In a common minimizing extension for $z_1,\ldots,z_q$, the first
opening is already at $x_0$ since $z_1=0$. Transport the others
from $x_{z_j}$ to $x_0$ at cost at most
$d(x_{z_j},x_0)\ln N$ apiece by valued wire transport
(\Mref, \S5.1). With all openings at $x_0$, take the product and apply the grouped
restriction. Thus $\lambda(P(t^r w))$ is at most
$q(\ln C+\ln(3/2)/M)+(\ln N)\sum_{j=2}^q d(x_{z_j},x_0)$.
Combining gives
\begin{equation}\label{eq:displace}
 \left(1-\frac1q\right)(\ln N)\max_j d(x_{z_j},x_0)
       \ \ge\ \gamma-\frac{\ln(3/2)}{M}-\frac{r\deg P}{q}.
\end{equation}
Choose $M$ large and then $r>0$ small. The right side is positive,
forcing $N>1$ and positive displacement for this fixed $M$.

\para{The disk conditions.}
In \eqref{eq:pin}, translating all shifts by the same element of
$\mathfrak m$ is an integral translation of $s$, preserving each
assisted cost by \Mref, Lemma~6.2. Permuting $\mathcal U$ preserves
the generic price and its Gauss lift. For affine indices
$z_j=a_j+b_j c$ with $a_j,b_j\in\mathfrak m$, the tensor inside
$\beta_\lambda$ is polynomial in $c$. The same lemma gives
specialization and the weighted submean inequality whenever the
outer indices remain in $\mathfrak m$. The subtracted constant is
common to every end, so both comparisons pass to the limit.

Finally $W(s+z)$ and $W(s)$ have the same nonzero reduction, and
their difference has entry valuations at least $\nu(z)$. At any
placement both prices are nonnegative. The entry bound and the
ordinary sum bound (\Mref, (5.1)--(5.2)) bound their difference in
price by $\ln(1+\exp(C_0-\nu(z)))$ for a format constant $C_0$.
The penalties agree at a fixed placement. Evaluating $V_0$ at $x_z$
and using (\Mref, (5.6)) gives
\[
    2c_1 d(x_0,x_z)^2\le M\ln(1+\exp(C_0-\nu(z)))
\]
for a constant $c_1>0$. Thus $d(x_0,x_z)\to0$ as $\nu(z)\to\infty$,
as required.
\end{proof}

Only the obstruction and the finite product criterion above use
the upstream formal supplement. In particular its
\texttt{MotionTree.star} concerns four slots with existential
parameters. The comparisons below for arbitrary lists and prescribed
parameters use the written argument of \Mref, \S\S7.1--7.3.

\subsection{The disk comparisons}

Keep $k,K_0,\nu$ as above and write $U=\mathcal U$ and
$\Ocal=\{z\in K_0:\nu(z)\ge0\}$, with $\nu(0)=+\infty$.
Fresh variables below are drawn from $U$.

Apply \Mref, \S\S7.1--7.3 to Lemma~\ref{lem:motion}. In a single rescaled spectral extension there are points $P(z,h)$, $z\in K_0$, $h\in\Q$, $h\le1$, with
\begin{equation}\label{eq:disk}
 d(P(z,h),P(z',h'))=h+h'-2\min\{h,h',\nu(z-z')\}.
\end{equation}
In particular there is no lower cutoff on depths. To see why the
number of sites is unrestricted, in any finite test take a common
leaf of sufficiently negative center valuation, equidistant from
all the leaves used in that test. Each prescribed point lies on
the segment to this leaf. Its distances from the two ends are $1-h$
and the complementary length. Both are harmonic whenever $h$ is,
so \Mref, Lemma~5.2 applies successively to all the points. Translation of all centers and permutation of $U$ preserve prices. We use the following specialization and submean comparisons at the end of \Mref, \S7.3, obtained there using Lemma 5.2. They hold for all finite lists and a fixed tensor over $k$. We state them for a shared bit with centers $z_i(c)=a_i+b_i c$ in $K_0[c]$.
\begin{enumerate}
\item At fixed depths, specializing $c=u$ fresh to any element of $\Ocal$ cannot increase price.
\item At $c=u$ take finitely many inner ends $c=\xi_j+t^{L_j}u$, with $\xi_j\in\Ocal$ of distinct residues, and one outer end $c=t^{-L_\infty}u$. All lengths $L_j,L_\infty$ are positive rationals and $u$ is fresh for all data. Write $h_{ij}$ for the end depths and $h_i$ for the central depths, all at most one. If
\begin{equation}\label{eq:harm}
      \sum_j\frac{h_{ij}-h_i}{L_j}=0\qquad\text{for every }i,
\end{equation}
including the outer end, then the corresponding prices satisfy
\begin{equation}\label{eq:sub}
                      \sum_j\frac{D_j-D}{L_j}\ge0 .
\end{equation}
\end{enumerate}
The coefficients can have arbitrary valuations by the rescaling in \Mref, \S7.2. A finite set of end data is chosen at a time.

Along $c=\xi+t^r u$ with fixed $\xi\in\Ocal$ and depths affine in $r$, the price is convex in the rational parameter $r$ wherever admissible. Use one inner end at zero in \eqref{eq:sub}, translating by $\xi$ after multiplying the parameter by the central power of $t$. At $r=0$ the values at $\xi+u$ and at $u$ coincide by the two opposite specializations with fresh variables. This also gives continuity at every interior parameter. If independent fresh variables are used as centers at nonnegative depths, the resulting price dominates that of any list of integral centers at the same depths. Specialize the centers one at a time, first ensuring all are fresh for the desired final list.

\section{The three-arm estimate}\label{sec:tripod}

For a tripod of radii $a=(a_1,a_2,a_3)$ define
\[
     J(a)=4\max_{p\in\Delta_3}\sum_i a_i p_i(1-p_i)
         =\sum_i a_i-\left(\sum_i a_i^{-1}\right)^{-1}.
\]
The reciprocal correction is zero if an arm vanishes. In the positive case the maximizing masses satisfy
$a_i(1-2p_i)=(\sum_j a_j^{-1})^{-1}$, which gives the formula. It is also the value of \eqref{eq:C} on this tripod. We will use both the generic estimate and a version in which the meeting point moves.

\begin{lemma}[Generic rays]\label{lem:generic}
Let $v_1,v_2,v_3$ be three distinct members of $U$. At fixed rational nonnegative $a_i$ the price of a bit shared by $P(v_i,\eps a_i)$ is
$\eps J(a)+o(\eps)$ as rational $\eps\downarrow0$.
\end{lemma}
\begin{proof}
We explain the specialization of the contact argument of \Mref, \S\S7.4 and 8.2. In place of the three constant centers of \S7.4 choose the fixed $v_1,v_2,v_3$. They are integral with distinct residues. A fourth center $c$ starts at a fresh indeterminate $u$. The three collision centers are $v_1,v_2,v_3$, and the unused finite center may be a constant in $k$. Thus the parameter test still has distinct residues and the same depths. The price along the unused arm is bounded by specialization as before. No coefficient of the tensor has been changed.

Here are the numerical steps of that argument. Let $D_\ell$ be the four-tip price at common depth $\ell$ and $D=\lim_{\ell\downarrow0}D_\ell/(2\ell)$, which exists by radial convexity. On the collision arm toward $v_i$, take $c=v_i+t^r u$, raise depths $i,4$ with slope $1/2$ and lower the other two with slope $-1/2$. At $r=2\ell$ both pairs merge and the cost is $2\ell$. Use slope $1/2$ at every site on the unused arm and change only the fourth depth on the outer arm, at slope $-2$. All four columns balance. At length $\ell$ the unused arm costs at most $D_{3\ell/2}$. Write $D^-_\ell$ for the outer end price, with fourth site $P(0,-\ell)$.

\para{Outer end.}
Here is the contraction of \Mref, pp.~29--30, with the present centers. Fix rationals $0<R<\lambda<1/2$. Write $D(\lambda,R)$ for the shared price with the first three sites at depth $\lambda$ and the fourth at $P(t^{-R}u,\lambda-2R)$. By \eqref{eq:disk} all four sites have distance $\lambda$ from $P(0,0)$. The fourth path passes through $P(0,-R)$, at distances $R$ and $\lambda-R$ from its endpoints. Contracting each path to length $\ell\le R$ therefore gives precisely the placement for $D^-_\ell$. The first three paths only use integrality of the $v_i$. Joint convexity gives
\[
                    \frac{D^-_\ell}{2\ell}\le
                    \frac{D(\lambda,R)}{2\lambda}.
\]
Take the upper limit in $\ell$. For fixed $\lambda$ the price on the right before division is convex in $R$ on a rational interval about zero by the one-inner-end comparison, so it tends to $D_\lambda$ as $R\downarrow0$. Then $\lambda\downarrow0$ gives $\limsup D^-_\ell/(2\ell)\le D$. Substituting the five ends in \eqref{eq:sub} gives $0\le3(1-D)+D$ in the limit, as in \Mref, (7.7). Hence $D\le3/2$.

\para{One tangent tripod.}
Fix any finite list on the three rays with nonnegative rational radii $a_j$, allowing repetitions and the origin. Put the sites at depths $\tau a_j$ on the corresponding rays for rational $\tau\downarrow0$. For every nonzero tensor over $k$ on this list its price is convex in $\tau$ and vanishes at zero. The price divided by $\tau$ therefore has a limit, finite by transport. In one rescaled spectral ultralimit these limits give compatible prices and are homogeneous under rational dilations by changing $\tau$. On a tensor of leg dimensions $q_j$, changing the radii to $a'_j$ costs at most $\sum_j |a'_j-a_j|\log_2 q_j$ by \S\ref{sec:rules}. Passing to the completion gives all real radii and homogeneity under every real dilation. The distance formula gives three infinite tripod rays.

In the collision toward $v_3$ set $L=2\ell$ and let $h$ be the remaining distance within each pair. The four-site price is at most $L+(h/L)(D_\ell-L)$. The first three tips have depths $(h/2,h/2,L-h/2)$ at the fixed centers. Write $D_{ijk}$ for the corresponding triple prices. For each
$\eta>0$ the duplicated-output comparison of \Mref, Lemma~8.2 and
\S8.2, yields
\[
 \frac{D_{123}+D_{124}}{2}+\frac h4
 \le L+\frac hL(D_\ell-L)+\eta h
 \le L+\bigl(\tfrac12+\eta+o(1)\bigr)h .
\]
Indeed the decoder there uses only the two within-pair distances $h$,
the four cross distances $L$, and the shared-label prices. The
low-rank correction costs at most $(1-\delta)L+2h$ for some
$\delta=\delta(\eta)>0$. First fix $0<h/L<\delta/2$, so this is below
the wire lower bound $L$. Let the decoder size tend to infinity at
fixed placement before taking $\ell\downarrow0$. The triple $124$ costs at least $L+h/4$ by \eqref{eq:zhou} and the formula for $J$. Thus $123$ costs at most $L+(1/4+2\eta+o(1))h$ without any symmetry assumption on the two prices. Divide by $\tau=h/2$ and keep $b=2L/h-1$ fixed. The resulting three-site limit is the one just constructed, independent of the choice of sequence for each rational $b$. Since $J(1,1,b)=b+3/2+1/(4b+2)$,
\[
    0\le D_{\rm tan}(1,1,b)-J(1,1,b)\le 4\eta,
                   \qquad b=2L/h-1 .
\]
For each $\eta>0$ this holds for every sufficiently large rational $b$ and hence by continuity for all sufficiently large real $b$. It follows that
\[
       \lim_{b\to\infty}\bigl(D_{\rm tan}(1,1,b)-J(1,1,b)\bigr)=0 .
\]
We now use the contact-at-infinity clause of \Mref, Proposition~8.1 (p.~30), as applied on p.~33. On a fixed homogeneous spectral tripod over an algebraically closed field, vanishing defect in the limit along one arm with the other two lengths fixed and positive implies equality at every positive triple. In the reciprocal variables of \Mref, \S11, the limit is a zero at $(1,1,0)$. The face-to-interior argument on pp.~42--43 supplies the conclusion. This step requires the tripod principle even though the initial contact occurs only in the limit. The transport bound gives the boundary cases.
\end{proof}

\begin{lemma}[Moving meeting point]\label{lem:parent}
Fix nonnegative rational $a,b,c$ and let $\mu=\mu(\eps)$ be rational, with $\mu=O(\eps)$. At a meeting point of depth $\mu$ let two tips go forward on distinct branches through lengths $\eps a,\eps b$. Let the third tip go back along the parent path through length $\eps c$. For arbitrary choices of the forward centers depending on $\eps$, the price is at most
\[
                        \eps J(a,b,c)+o(\eps).
\]
\end{lemma}
\begin{proof}
Translate the first center to zero. The second is $t^\mu$ times a unit, which may be replaced for an upper bound by $t^\mu v$ with $v$ fresh. A center for the third site is zero. At fixed $\eps$ the price of
\[
       P(0,\mu+\eps a),\qquad P(t^\mu v,\mu+\eps b),\qquad
       P(0,\mu-\eps c)
\]
is convex in $\mu$ by the one-inner-end test. On $[-1/2,1/2]$ it lies between zero and $\eps(a+b+c)$ for small $\eps$. The secant bound therefore changes the price by only $O(\eps|\mu|)$ in moving the base back to zero.

Assume $c>0$. For a fixed small rational $\tau>0$ and rational $0<s<\tau c$, consider
\[
              P(0,\tau a),\qquad P(v,\tau b),\qquad
              P(t^{-s}u,\tau c-2s)
\]
with $u$ fresh. All three distances from $P(0,0)$ are the indicated $\tau$-scaled radii. The third path initially moves toward negative depths for distance $s$. Contract each segment from the origin by $\eps/\tau$. If $\eps c\le s$, the third site becomes precisely $P(0,-\eps c)$. Joint convexity bounds the price divided by $\eps$ by the displayed price divided by $\tau$. Take first $\eps\downarrow0$, then $s\downarrow0$, using continuity along the ray with signed $s$. At $s=0$ the three centers are integral, so Lemma~\ref{lem:generic} and specialization give the assertion on letting $\tau\downarrow0$. If an arm is zero, the two extreme sites span the list and the conclusion follows directly.
\end{proof}

\section{Keeping the maximizing masses fixed}\label{sec:sweep}

Consider a finite rooted metric tree with $m\ge3$ distinct leaves and rational positive edge lengths. The root lies in their span with at least two outgoing components. Write $a_i$ for the depth of leaf $i$ and $\ell_{ij}$ for the depth of its meeting with leaf $j$. Thus $\min_{i\ne j}\ell_{ij}=0$ and $a_i>\ell_{ij}$ for $j\ne i$. We will use the following stronger form of the finite result.

\begin{proposition}\label{prop:uniform}
For each sufficiently small positive rational $\eps$, take \emph{any} centers $z_i=z_i(\eps)\in\Ocal$ with $\nu(z_i-z_j)=\eps\ell_{ij}$ for $i\ne j$. Let $D_\eps$ be the cost of a bit shared among the points $P(z_i,\eps a_i)$. Then
\[
                     \lim_{\eps\downarrow0}D_\eps/\eps=C(V).
\]
The same conclusion holds along any sequence of such realizations.
\end{proposition}

\subsection{Stationarity and inactive leaves}

For a probability vector $p$ let $w_e$ be the total mass on one side of edge $e$. Summing the contributions of all splits gives
\begin{equation}\label{eq:treeq}
       Q_d(p)=4\sum_e |e|w_e(1-w_e).
\end{equation}
This is concave, strictly so on the leaf simplex because of the positive final edges. The unique maximizing $p$ is rational. Indeed the linear stationarity equations on its positive support together with the sum constraint have rational coefficients and a unique solution on that face, by strict concavity.

Write $V_p(x)=\sum_i p_i d(x,i)$. By first variation, $V_p(i)$ has a common value $v$ on the positive support and is no larger on the other leaves. Lengthen the pendant of each zero-mass leaf by $v-V_p(i)$. Its potential increases by that amount, while all potentials at other original leaves of positive mass stay fixed. Thus $p$ is stationary on the whole new leaf set, still maximizing with the same value. This only increases the price in the disk, since the old points lie in the span of the new ones, whose centers are unchanged. In view of the lower bound \eqref{eq:zhou} we can henceforth assume stationarity at all leaves.

At every point of the tree $V_p\le v$ by convexity along paths. A pendant slope toward leaf $i$ equals $1-2p_i$, so $p_i\le1/2$. Equality would make the first genuine branching point on the way back from $i$ also a maximizer of $V_p$. At such a point every outgoing component would need mass at least $1/2$, which is impossible. Hence $p_i<1/2$ for all $i$. The root cannot maximize $V_p$ either, by convexity on a leaf-to-leaf path through the root and strict increase near its endpoints. With $b=v-V_p(\text{root})>0$, stationarity gives
\begin{equation}\label{eq:stat}
          (1-2p_i)a_i=b+2\sum_{j\ne i}p_j\ell_{ij}.
\end{equation}

\subsection{One parameter for all branch levels}

Fix further independent variables $v_i$ fresh for the centers and a further fresh $u$. For rational $r\ge-b$, let
\begin{align}
   m_{ij}(r)&=\min(r,\ell_{ij}),\qquad
   a_i(r)=\frac{b+2\sum_{j\ne i}p_jm_{ij}(r)}{1-2p_i},\label{eq:clip}\\
   Z_i(c)&=z_i+v_i c,\qquad
   c=t^{\eps r}u,\qquad X_i(r)=P\big(Z_i(c),\eps a_i(r)\big).\label{eq:centers}
\end{align}
The variables $v_i,u$ can be chosen anew at each $\eps$ and then kept fixed throughout the parameter test. Pairwise center differences have valuation $\eps m_{ij}(r)$, including at equal exponents by freshness.

All depths reach the prescribed pairwise meetings. On $-b\le r\le0$,
\begin{equation}\label{eq:negative}
                    a_i(r)=r+\frac{b+r}{1-2p_i}.
\end{equation}
In particular all sites coincide at $r=-b$. For $0\le r<a_i$ use
$a_i\min(r,\ell_{ij})\ge r\ell_{ij}$ and \eqref{eq:stat} to get
\[
     a_i(1-2p_i)\big(a_i(r)-r\big)\ge b(a_i-r)>0.
\]
For $r\ge a_i$ the depth is $a_i$ and every incident meeting lies strictly below it. All depths thus have strict margins above the incident meetings for $r>-b$.

Let $d(r)$ be the distance table from \eqref{eq:disk} divided by $\eps$. The potentials at all leaves of $d(r)$ still agree, now with value $b+\sum_i p_i a_i(r)$ by \eqref{eq:clip}. It follows from \eqref{eq:treeq} that
\begin{equation}\label{eq:energy}
            E(r):=Q_{d(r)}(p)=2\left(b+\sum_i p_i a_i(r)\right)
                = C_{d(r)}(V).
\end{equation}
In particular $E$ is affine between consecutive distinct meeting levels, with the initial endpoint $-b$ included.

We need only finitely many parameter values. Choose a rational
$T>\max_i a_i$ and order the distinct elements of
\[
        \mathcal R=\{-b\}\cup\{\ell_{ij}:i<j\}\cup\{T,T+1\}.
\]
Given any sequence of scales and centers as in Proposition~\ref{prop:uniform},
write $D_\eps(r)$ for the price at \eqref{eq:centers}, and put
\begin{equation}\label{eq:gap}
 g(r)=\limsup_{\eps\downarrow0}\big(D_\eps(r)/\eps-E(r)\big)
                       \qquad(r\in\mathcal R).
\end{equation}
These numbers are nonnegative by \eqref{eq:zhou} and finite by
transport from the shallowest common meeting. We have $g(-b)=0$.
At $T$ and $T+1$ the perturbations of the centers have valuation
above every tip. Thus both configurations agree with the original
one by \eqref{eq:disk} and $g(T)=g(T+1)$. It suffices to prove that
the successive slopes of $g$ are nondecreasing. The last slope is
zero, so then $g$ cannot increase from its initial zero.

\begin{figure}[ht]
\centering\input{sweep}
\caption{The sweep with $a=(6,7/2,5/2,2)$ and meetings $\ell_{12}=\ell_{34}=1$, the rest zero. The masses $(3,2,2,1)/8$ are stationary throughout. Here $b=1$ and the final price is $10$.}
\label{fig:sweep}
\end{figure}

\section{Repairing convexity at each meeting}\label{sec:knots}

We prove Proposition~\ref{prop:uniform} by induction on the number of leaves. For one or two sites the claim is the price rule itself. At a meeting level several pairs can lose slope at once. We give each pair its own direction in the disk.

Take any three consecutive levels $R-h_-,R,R+h_+$ of $\mathcal R$. The middle level is a meeting level or $T$. Apply the disk comparison at $c=t^{\eps R}u$, using $c/t^{\eps R}$ as the variable. The outer arm of length $\eps h_-$ and the inner arm at zero of length $\eps h_+$ go to the two adjacent parameters, with depths given by \eqref{eq:clip}.

For every unordered pair $I=\{i,j\}$ with $\ell_{ij}=R$, add a separate inner arm at the unit
\begin{equation}\label{eq:xi}
                \xi_I=\frac{z_j-z_i}{t^{\eps R}(v_i-v_j)} .
\end{equation}
Their residues are nonzero and all distinct. An equality for two different pairs would give a linear identity between two differences of independent variables with different supports and nonzero coefficients independent of those variables. This works also in characteristic two. For any pair at a different level its putative collision parameter is not a unit. At the end of this extra arm of length $\eps L_I$, increase only the depths of $i$ and $j$, at the respective slopes
\begin{equation}\label{eq:pairslopes}
                         \frac{2p_j}{1-2p_i},\qquad
                         \frac{2p_i}{1-2p_j}.
\end{equation}
The lengths $L_I$ will be fixed positive rationals before taking $\eps$ to zero. At $R=T$ there are no extra arms.

\para{Balance.}
Each slope lost by $a_i(r)$ at $R$ is restored exactly once in \eqref{eq:pairslopes}. This verifies \eqref{eq:harm}. At each extra end the center valuation for its chosen pair increases by $\eps L_I$ and all the others remain at their central values, by \eqref{eq:xi}. We shall check that both tips reach the new meeting. Then every meeting depth is likewise harmonic across the test, since $m_{ij}$ loses one unit of slope exactly at its own level. Every pair distance is therefore harmonic. So is twice the mean distance at the fixed masses $p$, without any new optimization. For fixed lengths, all end depths are at most one for sufficiently small $\eps$.

\para{The length of an extra arm.}
Fix $I=\{i,j\}$, abbreviate $L=L_I$ and put $q=p_i+p_j$. Because $i,j$ have the same truncated meetings with all outsiders, \eqref{eq:clip} gives
\begin{equation}\label{eq:equalheight}
    B=(1-2p_i)(a_i(R)-R)=(1-2p_j)(a_j(R)-R)>0 .
\end{equation}
At its extra end the length beyond the new meeting for $i$, in units of $\eps$, is
\[
         a_i(R)-R+\frac{2q-1}{1-2p_i} L
          =\frac{B+(2q-1)L}{1-2p_i}.
\]
The expression for $j$ has the same numerator. We estimate the price at the extra end in the two cases below. The energy at that end always means $Q$ of the unscaled distances at the original $p$.

\begin{figure}[ht]
\centering\input{collision}
\caption{An extra parameter arm repairs the slope for pair $i,j$. When $p_i+p_j<1/2$ the tips merge at a finite length. When $p_i+p_j>1/2$ both forward arms grow along with the segment back toward the root. At equality the two forward lengths stay bounded.}
\label{fig:collision}
\end{figure}

\para{Light pair, $q<1/2$.}
Take $L=B/(1-2q)$. Both tips reach the new meeting and coincide. The list obtained by merging them has one fewer leaf. Its shallowest meeting is still at depth zero and all its pendants have positive length. Indeed the meeting with any outside leaf is at most $R$, while the new tip is at $R+L$. If $R=0$, at least one outside leaf remains. Every center is integral. The shifted depths still obey \eqref{eq:stat} with the respective new pair meetings, since the contribution $2p_j L$ for $i$, and its counterpart for $j$, is exactly restored by \eqref{eq:pairslopes}. Thus all potentials agree and pushing the masses onto the merged list gives a maximizing distribution, by \eqref{eq:treeq}. The induction hypothesis applies, including when the centers depend on $\eps$. The price divided by $\eps$ minus the end energy tends to zero.

\para{Heavy pair, $q\ge1/2$.}
Use arbitrarily large fixed rational $L$. Both tips reach their new meeting. Move all outside sites to the root at depth zero. This changes the price divided by $\eps$, and also the end energy, by a bounded amount independent of $L$, since the outside depths have not changed. The three remaining arms about the new meeting have lengths, in units of $\eps$,
\begin{equation}\label{eq:heavy}
 \left(a_i(R)-R,\ a_j(R)-R,\ R\right)+
    L\left(\frac{2q-1}{1-2p_i},\ \frac{2q-1}{1-2p_j},\ 1\right).
\end{equation}
The last arm points back to the root. For fixed $L$ the meeting depth is $\eps(R+L)$, so Lemma~\ref{lem:parent} applies. The coefficient of $L$ has optimal tripod masses $(p_i,p_j,1-q)$. For $q>1/2$ each arm times one minus twice its mass equals $2q-1$. For $q=1/2$ the first two coefficients vanish and each end of the remaining wire carries half the mass. For either sign of the bounded initial perturbation, the maximum and the value at these masses change by at most the sum of absolute changes in the arms, by \eqref{eq:treeq}. Thus the upper limit of the rescaled price minus the end energy is bounded independently of $L$.

\para{End of the induction.}
Subtract the harmonic energy identity from \eqref{eq:sub}. Move the central term to the left and take upper limits of the rescaled gaps as $\eps\downarrow0$. The positive reciprocal-length weights allow this step. For light pairs the end contributions vanish. We may drop their extra positive coefficients multiplying $g(R)$ on the left since $g(R)\ge0$. For heavy pairs now let $L$ tend to infinity, so their contributions, each bounded above by a constant times $1/L$, vanish in the upper estimate. We obtain
\[
      \left(\frac1{h_-}+\frac1{h_+}\right)g(R)
       \le \frac{g(R-h_-)}{h_-}+\frac{g(R+h_+)}{h_+}.
\]
Equivalently the slope to the left of $R$ is at most that to its right.
This holds at every interior level, including $T$. The last slope is
zero, so $0\le g(T)\le g(-b)=0$. Recalling the reduction for
inactive leaves proves Proposition~\ref{prop:uniform}.
\hfill$\square$

\section{Simultaneous attainment}\label{sec:simult}

\begin{proof}[Proof of Theorem~\ref{th:tree}]
Start with the leaves of a finite rational tree of positive diameter. Choose a root at a branch point or, for a pair, at the midpoint of its segment. At each vertex assign distinct constants of $k=\overline{\F}_p$ to its children. For the center of a leaf sum, along the path to it, the constant attached to each child times $t^{\eps h}$ where $h$ is the depth of the child's parent. The first distinct coefficients give exactly the desired pairwise valuations. Use leaf depths scaled by $\eps$.

We check every subset of the same placement. For a subset with at least two sites the first meeting might be at a depth $\eps L>0$. Translate by one of its centers, divide the resulting centers by $t^{\eps L}$ and call them $z_i$. Let $a_i$ be the corresponding depths relative to this first meeting in unscaled units. With fresh $u$, consider
\[
                     P(t^\mu u z_i,\mu+\eps a_i).
\]
At $\mu=\eps L$, specialization to $u=1$ bounds the desired price from above by this one. The latter is convex in $\mu$ and lies between zero and $\eps\sum_i a_i$ throughout $[-1/2,1/2]$ for small $\eps$. Its change from $\mu=0$ to $\mu=\eps L$ is therefore $O(\eps^2)$. At zero the centers are integral with the required meetings. Proposition~\ref{prop:uniform} and \eqref{eq:zhou} now give the exact limit for this subset of size at least three. For a pair the claim is the wire formula itself. All subsets work for the same sequence of placements.

After division of prices by $\eps$, the full price tends to the positive number $C(V)$. Normalize by the full price and pass to a compactness limit on these parties. Multiplying by $C(V)$ recovers exactly the desired scaled system. For arbitrary real lengths, interior marks and coincident labels, take the finite spanned tree, attach a small positive pendant at each mark separately, and approximate all lengths by positive rational numbers. The maximum in \eqref{eq:C} is continuous in the distance table, since each fixed-probability expression changes by at most twice the largest entrywise change. Another compactness limit proves the result for every finite list. A list of diameter zero has all nonzero tensor prices zero. Regrouping coincident sites costs nothing for an arbitrary tensor by finite wire transport in both directions \cite[\S2.2]{E}.

\para{Field transfer.}
The disk has been used only over $\overline{\F}_p$.
For each fixed finite party set of positive diameter, restrict the
normalized point in characteristic $p$ to $\F_p$. Extend it to any field of that characteristic by \cite[Lemma 2.3]{E}, preserving the joint evaluations of all binary labels. Restore the prescribed scale. In characteristic zero use the prime-field limit in the proof of \cite[Lemma 7.1]{E}. Explicitly, take primes tending to infinity. For each rational tensor in standard bases, evaluate its reduction at the corresponding normalized points for all sufficiently large primes. The values are bounded by the product of dimensions. Pass to a diagonal subsequence for the countably many tensors. Every fixed direct sum or product identity survives reduction at all sufficiently large primes. So does each restriction, since its local maps have only finitely many rational entries. Thus the limit satisfies the spectral axioms. For every binary label the prescribed normalized value is
$2^{C(S)/C(V)}$, independent of $p$, so all these equalities survive
together. Extend from $\Q$ to the desired field, again by
\cite[Lemma 2.3]{E}, and multiply the logarithmic prices by $C(V)$.
Only the label values need to agree across primes. The pinned sites
and even the witness lists may vary with $p$.

\para{Arbitrary trees.}
Over the chosen field, on each nonempty finite list take the compact set of scaled prices with the prescribed label values, using zero prices at diameter zero. Include the conditions of agreement for every finite inclusion, change of order and grouping of repeated sites. These are closed conditions in the product of the compact sets, and each finite set of them is met by working on the finite union of its sites. Indeed on each sublist of positive diameter, subset normalization \cite[Lemma~2.32]{Zhou} recovers a spectral point at exactly the prescribed scale. The finite intersection property gives one system on the entire tree.
\end{proof}

%% file: sweep.tex
\begin{tikzpicture}[x=1pt,y=1pt,line cap=round,line join=round,
 leafdot/.style={circle,inner sep=1.8pt,fill=ink,draw=white,outer sep=.7pt}]
\node[leafdot,fill=sea] at (29,58) {};
\node[font=\small] at (29,70) {$1,2,3,4$};
\node[text=quiet] at (29,0) {$r=-1$};
\foreach \s/\r/\labtext in {119/0/0,240/.5/{\frac12},373/1/1}{
 \begin{scope}[shift={(\s,55)}]
  \coordinate (p) at ({-11*\r},0); \coordinate (q) at ({11*\r},0);
  \draw[rust,line width=2pt] (p)--(q);
  \foreach \pt/\angle/\arm/\j/\pos in {p/137/{4+\r}/1/above left,p/222/{2+.5*\r}/2/below left,q/43/{2-.5*\r}/3/above right,q/-48/{4/3-\r/3}/4/below right}{
   \draw[sea,line width=1.5pt] (\pt)--++(\angle:{11*(\arm)}) coordinate (z);
   \node[leafdot] at (z) {};
   \node[\pos,font=\small,inner sep=2.2pt] at (z) {$\j$};
  }
  \fill[rust] (0,0) circle(2.05pt);
  \node[text=quiet] at (0,-55) {$r=\labtext$};
 \end{scope}
}
\end{tikzpicture}

%% file: collision.tex
\begin{tikzpicture}[x=1pt,y=1pt,line cap=round,line join=round,
 twig/.style={sea,line width=1.5pt},knotdot/.style={fill=sea,circle,inner sep=2.15pt}]
 \foreach \s/\kind/\labeltext in {0/0/{At the meeting},145/1/{$q<1/2$},290/2/{$q>1/2$}}{
  \begin{scope}[shift={(\s,0)}]
   \coordinate (p) at (62,29); \coordinate (q) at (62,49);
   \draw[hair,line width=.95pt] (23,20)--(p)--(101,20);
   \draw[quiet,line width=1pt] (p)--(q);
   \foreach \x/\y in {23/20,62/29,101/20,62/49} \fill[quiet] (\x,\y) circle (1.7pt);
   \ifcase\kind
    \draw[twig] (34,83) node[knotdot]{} node[above left]{$i$}--(q)--(90,94) node[knotdot]{} node[above right]{$j$};
   \or
    \draw[rust,line width=1.9pt] (q)--node[right]{$L$}(62,91) node[knotdot]{} node[above=3pt]{$i,j$};
   \or
    \draw[rust,line width=1.9pt] (q)--node[right]{$L$}(62,72);
    \draw[twig] (30,97) node[knotdot]{} node[above left]{$i$}--(62,72)--(94,108) node[knotdot]{} node[above right]{$j$};
   \fi
   \node[text=quiet,font=\small] at (62,0) {\labeltext};
  \end{scope}
 }
\end{tikzpicture}

%% file: gluing.tex
\section{Interpolation between opposite groupings}
\label{sec:algebra}

Let $k$ be a field and let $I$ be a finite set of at least two parties.
We take tensors over $k$ up to mutual restriction, writing $T\preceq U$
if $T$ is obtainable from $U$ by one linear map per party. The sum
is the direct sum $\oplus$ and the product is the Kronecker product,
written by juxtaposition. The integer $m\ge1$ is represented by the
diagonal
\[
                           \lab m=\sum_{i=1}^m e_i^{\otimes I}.
\]
A spectral point is an order-preserving semiring homomorphism to
$\R_{\ge0}$ preserving zero and one. Its value at a nonzero tensor is
at least one and at most the product of the local dimensions.

Write $I=A\sqcup B$ with both parts nonempty. Let $G_A$ group all
legs in $A$ into one leg, leaving the $B$ legs separate, and define
$G_B$ symmetrically. Each grouping respects the order and the semiring
operations. In a direct sum the grouped space has extra mixed blocks
on which the tensor vanishes. Removing these blocks and reinstating
them by zero padding are local maps. Products commute with grouping
up to local permutations.

The support on a leg of a nonzero tensor is the image of its
flattening onto that leg. A tensor is concise when every leg space is
its support. Restricting the spaces to these supports gives a concise
representative. A symmetry is a tuple of invertible local maps fixing
the tensor.
Mutual restriction preserves the local flattening ranks. Between
concise representatives the restricting maps are therefore
isomorphisms, so the following test is independent of the representative.

\begin{definition}\label{def:regular}
For the partition $A\sqcup B$, say that $T\ne0$ satisfies the
\emph{support condition} if in each of $G_A T$ and $G_B T$, after
passing to concise representatives over an algebraic closure, some
group of symmetries acts absolutely irreducibly on the grouped
leg. This means that the span of its action is the full endomorphism
algebra of that leg. The groups may differ for the two tests.
\end{definition}

\begin{theorem}[Opposite groupings]\label{thm:opposite}
Let $f_0$ be any spectral point on $\{*\}\sqcup B$ and $g_0$ any
spectral point on $A\sqcup\{*\}$. Put
$f=f_0\circ G_A$ and $g=g_0\circ G_B$. For any $0\le t\le1$
there is one spectral point $h$ on $I$ satisfying
\[
                        h(T)=f(T)^{1-t}g(T)^t
\]
simultaneously for all $T$ satisfying Definition~\ref{def:regular}.
\end{theorem}

The theorem prescribes evaluations on a family. A geometric mean
of spectral points need not be additive on the whole semiring.
Corollary~\ref{cor:dominated} will give an upper bound everywhere else.
Vrana and Zuiddam \cite[Theorem~4.1 and Lemma~4.5, pp.~30--32]{VZ}
interpolate toward a single-leg flattening rank. Here both ends can be
arbitrary points after opposite groupings. The extra step is a
simultaneous lift on the side complementary to their quotient map.

\subsection{The cover inequality}

By Strassen's joint field-extension theorem
\cite[Theorem~3.10]{Strassen}, also proved in
\cite[Lemma~2.3]{E}, extend the input spectral points to an algebraic
closure with their values on original tensors unchanged. An output
point there restricts to one over $k$. We may work over this closure
throughout the proof. In particular it contains a root of unity
$\zeta\ne1$, of order three in characteristic two and order two
otherwise.

The support condition is closed under Kronecker products. Concise
supports multiply, and for two actions spanning full endomorphism
algebras, the product group spans the tensor product of those algebras.
Every $\lab m$ satisfies the condition. After grouping, discard
redundant copies of each coordinate. Simultaneous permutations and
diagonal transformations on any chosen leg, multiplying a single
coordinate by $\zeta$ and compensating by $\zeta^{-1}$ at another
leg, preserve the diagonal. Subtracting the identity and dividing by
$\zeta-1$ produces a coordinate projection. Together with permutations
these span all matrix units. This includes groupings leaving only two
parties. A one-dimensional grouped support requires only the trivial
action.

The following variant removes a finiteness hypothesis from the subspace argument of Vrana and Zuiddam. Their Lemma~3.6 treats a finite group over any field and Lemma~3.13 treats a compact group over $\mathbb C$ \cite[pp.~23--24, 28]{VZ}.

\begin{lemma}[Subspace intersection]\label{lem:genericgroup}
Let any group $G\subseteq\mathrm{GL}(V)$ act irreducibly on a nonzero finite-dimensional vector space over any field. For subspaces $X,W$ of $V$ there is a $g\in G$ with
\[
          \dim(X\cap gW)\le \frac{\dim W}{\dim V}\dim X.
\]
\end{lemma}
\begin{proof}
We use a finite list of group elements, without assuming it is a subgroup. Let $d=\dim V$, $w=\dim W$, and choose $g_1,\ldots,g_m$ from $G$ forming a basis of its linear span in $\End(V)$. Thus $m\le d^2$. For every nonzero subspace $Y$ one has $\sum_i g_iY=V$, since this sum is the span of its orbit.

Following \cite[Lemma~3.6]{VZ}, use the supermodular function
\[
             f(Y)=d\dim(Y\cap W)-w\dim Y.
\]
Indeed $(Y\cap W)+(Z\cap W)\subseteq(Y+Z)\cap W$, so the dimension formula gives $f(Y)+f(Z)\le f(Y+Z)+f(Y\cap Z)$. The function vanishes at $0,V$ and is bounded above by $d^2$.

Here is the contraction step. If $F$ has these supermodularity and endpoint properties and $F\le M$, then
\[
        (\mathcal AF)(Y)=\frac1m\sum_i F(g_iY)
                     \le (1-1/m)M .
\]
For $Y\ne0$, successively replace two subspaces by their sum, paying at most $M$ for their intersection. The last sum is $V$, with value zero. For $Y=0$ the bound is immediate. Averaging preserves supermodularity and both endpoint values. After $N=\lceil m(1+2\ln d)\rceil$ steps we get
\[
                  (\mathcal A^N f)(X)\le (1-1/m)^N d^2<1 .
\]
Some word $h$ of length $N$ in the chosen group elements therefore has $f(hX)<1$. Since $f$ is integral, $g=h^{-1}$ works.
\end{proof}

Consequently reverse monotonicity \cite[Lemma~4.3, p.~31]{VZ} holds for arbitrary symmetry groups in the following form. If $U$ is concise and every power of $U$ has
an irreducible symmetry action on a distinguished leg, then for any
linear map $\pi$ on that leg, and any spectral point $\psi$,
\begin{equation}\label{eq:reverse}
     \psi((\pi\otimes1)U)
              \ \ge\ \frac{\rk\bigl((\pi\otimes1)U\bigr)}
                                {\rk(U)}\,\psi(U).
\end{equation}
Ranks here are the flattening ranks at the distinguished leg.
Indeed let $d=\rk(U)$ and let $r>0$ be the projected rank, the zero case being immediate. For $U^{\otimes n}$ use Lemma~\ref{lem:genericgroup} successively with $W=\ker(\pi^{\otimes n})$ and $X$ the current intersection, initially the whole leg. Each step reduces the dimension by a factor at most $1-(r/d)^n$. After at most $\lceil(d/r)^n(1+n\ln d)\rceil$ steps the intersection is zero. As in \cite[Lemmas~3.7--3.8, pp.~24--25]{VZ}, stack the corresponding maps $\pi^{\otimes n}g^{-1}$ on that leg. The stack has a left inverse. Each projected tensor is equivalent to the ordinary projection by symmetry on the other legs. Applying the left inverse on the distinguished leg and adding components on all others recovers $U^{\otimes n}$ from their direct sum. Taking $n$th roots gives \eqref{eq:reverse}.

One can start with a nonconcise tensor by restricting $\pi$ to the
support. Inclusions of the other supports have left inverses and do
not affect either spectral value.

\begin{lemma}[Complementary fractions]\label{lem:cover}
For any $T$ satisfying the support condition and arbitrary summands
$U,V$, one has
\begin{equation}\label{eq:cover}
       T\preceq U\oplus V
       \quad\Longrightarrow\quad
             1\le\frac{f(U)}{f(T)}+\frac{g(V)}{g(T)} .
\end{equation}
\end{lemma}

\begin{proof}
Write the restriction as $T=Y+Z$ on the spaces of $T$, where
$Y\preceq U$ and $Z\preceq V$. Put
$P=\bigotimes_{i\in A}V_i$, $Q=\bigotimes_{i\in B}V_i$, where $V_i$
are the leg spaces of $T$. Regard $T,Y,Z$ as maps $Q^*\to P$ and put
\[
        r=\rk T,\qquad D=\im T\cap\im Z,\qquad d=\dim D.
\]
Here $r>0$. For the quotient $\pi:P\to P/\im Z$, the maps
$\pi T=\pi Y$ have rank $r-d$. The space $P$ is one leg in the first
grouping. By \eqref{eq:reverse} and monotonicity,
\[
         \frac{r-d}{r}f(T)
            \le f_0((\pi\otimes1)G_A T)
             =  f_0((\pi\otimes1)G_A Y)
            \le f(U).
\]

For the second grouping choose an isomorphism $k^d\to D$ followed
by inclusion into $P$. Call the resulting map $J$. Its image is in
both column spaces, so it lifts through both maps. In other words,
there are $L,M:k^d\to Q^*$ with
\[
                              J=TL=ZM.
\]
As a tensor in $P\otimes(k^d)^*$, this is the image of $T$ by the
grouped-leg map $L^*$ and of $Z$ by $M^*$. It has flattening rank
$d$. Applying \eqref{eq:reverse} on the opposite side gives
\[
         \frac{d}{r}g(T)
             \le g_0((1\otimes L^*)G_B T)
              =  g_0((1\otimes M^*)G_B Z)
             \le g(V).
\]
For $d=0$ use only the first bound, and for $d=r$ only the second.
Otherwise add them after dividing by the respective positive values.
\end{proof}

\subsection{From a cover to a spectral point}

\begin{proof}[Proof of Theorem~\ref{thm:opposite}]
The last lemma establishes the cover property of
\cite[Definition~2.7, p.~17]{VZ} with constant one, including all powers.
For clarity we give the short specialization of their interpolation
argument to this setting.

Let $\A$ consist of \emph{all} tensors satisfying the support condition. This set contains the positive integers and is closed under products. The subsemiring it generates consists of finite sums of elements of $\A$, including the empty sum. Put $w=f^{1-t}g^t$ on
$\A$. If $T\preceq\bigoplus_i U_i$ with $T,U_i\in\A$, partition the
summands according to which of $f(U_i)/f(T)$ and $g(U_i)/g(T)$ is
smaller, breaking ties arbitrarily. Apply \eqref{eq:cover} to the
resulting two direct sums, allowing one to be zero. Additivity of
$f,g$ gives
\[
   1\le \sum_i\min\left\{\frac{f(U_i)}{f(T)},\frac{g(U_i)}{g(T)}\right\}
     \le \sum_i \frac{w(U_i)}{w(T)} .
\]

Now suppose $\bigoplus_{j=1}^b S_j\preceq\bigoplus_i U_i$ with all
terms in $\A$. Take $n$th powers. By multinomial expansion the left
side is a direct sum of at most $(n+1)^b$ monomials, since each
multinomial coefficient is itself a diagonal factor. Each such
monomial is a restriction of the right side. The last inequality
applied separately to them gives
\[
       \left(\sum_{j=1}^b w(S_j)\right)^n
            \le (n+1)^b\left(\sum_i w(U_i)\right)^n .
\]
Taking $n$th roots and letting $n$ tend to infinity proves
monotonicity of the proposed additive extension. Applying it both
ways shows that the extension is well defined, and multiplicativity
follows by distributivity. Thus it is a spectral point on the
subsemiring with the induced order. Strassen's extension theorem
\cite[Proposition~3.3]{Strassen}, in the form
\cite[Proposition~2.15, p.~20]{VZ}, extends it to the full semiring.

The extension agrees with $w$ on the entire family $\A$ simultaneously.
\end{proof}

\subsection{Tensors to which the theorem applies}

The following families all occur together at the point supplied by
Theorem~\ref{thm:opposite}.

\begin{enumerate}
\item Every nonzero tensor of flattening rank one across $A\mid B$
qualifies. In particular this covers arbitrary tensors supported on
only one side, regardless of the symmetries of their individual legs.
\item A shared label is a diagonal on any nonempty subset, padded
by trivial legs. After grouping, redundant coordinates of that
label can be dropped. A label entirely within the grouped party
becomes a nonzero vector on one leg. Otherwise the same permutations
and diagonal operations as for $\lab m$ apply. This covers products
of shared labels, including graph and hypergraph tensors.
\item Every tensor with square invertible flattening across $A\mid B$
qualifies. After grouping $A$, a change of basis identifies it with
the product of identity wires to the individual parties in $B$.
The other grouping gives the symmetric statement.
\end{enumerate}

There is also a useful version for linear subspaces. Work over the
algebraic closure and take $P_0\subseteq P$ and $Q_0\subseteq Q$ of
equal positive dimension. Assume that a group acting by
individual local maps on $A$ preserves $P_0$ and acts absolutely
irreducibly there, and likewise for $Q_0$ on $B$. Every nondegenerate
pairing tensor in $P_0\otimes Q_0$ satisfies the support condition.
In the $A$ grouping compensate the action on $Q_0$ by its dual
on $P_0$, identified with $Q_0^*$ by the pairing. In the $B$
grouping interchange the two spaces. Each local support is preserved
by the symmetries, so the test remains valid after passage to concise
representatives.

For example, take both supports to be the symmetric tensors in
$(k^2)^{\otimes m}$ in characteristic zero or characteristic greater
than $m$. Over the algebraic closure, simultaneous diagonal matrices
span the projections onto the $m+1$ lines of fixed Hamming weight,
by interpolation. Upper and lower unipotent matrices link neighboring
lines in both directions. In the basis of sums of words of each
weight $j$, the adjacent coefficients are $j+1$ going up and
$m-j+1$ going down, whenever that neighbor exists. Sandwiching
between projections and composing gives every matrix unit. Thus
every invertible pairing between these two symmetric supports qualifies.

\section{Gluing at a point}\label{sec:glue}

Let $(X,o_X)$ and $(Y,o_Y)$ be pointed spectral spaces over $k$.
Form $X\vee Y$ by identifying $o_X$ and $o_Y$ to a point $o$.
Keep the distances on each space and set
\[
        d(x,y)=d_X(x,o_X)+d_Y(o_Y,y)\qquad(x\in X,\ y\in Y).
\]
Let $p_X,p_Y$ denote the projections collapsing the opposite space
to its marked point.

\begin{theorem}[Point gluing]\label{thm:wedge}
The wedge $X\vee Y$ admits a compatible price system preserving every
tensor price on each space and satisfying
\begin{equation}\label{eq:sum}
      \delta(S)=\delta_X(p_X S)+\delta_Y(p_Y S)
\end{equation}
for all finite $S$. More generally the same system assigns to every
mixed tensor satisfying the support condition the sum of its prices
at the two projected placements.
\end{theorem}

\begin{proof}
Take finite site lists $A\subseteq X$, $B\subseteq Y$, including a
separate copy of the root on each side. Write $H_X,H_Y$ for the price
functions on these lists and $c_X,c_Y$ for their full-label prices.
Suppose first both scales are positive. Define $f_0$ by the
normalized placement on $Y$ with the merged $A$-party at $o_Y$,
co-located with the root party already in $B$. Similarly $g_0$ uses
the normalized placement on $X$ with the merged $B$-party at $o_X$.
Apply Theorem~\ref{thm:opposite} with
\[
              t=\frac{c_X}{c_X+c_Y},\qquad
              H=(c_X+c_Y)\log_2 h .
\]
For each permitted tensor the resulting price is the sum of the two
projected prices. A tensor supported on one side alone collapses
to one site in the other projection. This preserves all original
prices. Every shared label is permitted, giving \eqref{eq:sum}.
All pairs, including the two copies of the root, now have the
claimed distances. The two roots can be identified by transport.
When one scale vanishes, all sites on that side have distance zero
from the root. Duplicate the root in the other list and use its original
prices. If both scales vanish, all nonzero tensors have price zero.

For arbitrary systems, impose all finite placement conditions at
once. A finite set of positive diameter has fixed scale by
\eqref{eq:sum}. Its normalized spectral points form a compact space.
The conditions on each finite list are closed, including compatibility
across lists. Every finite system of these conditions is solved by
the construction on the union of its sites together with the two
roots. Restricting a positive-scale system to a subset of positive
diameter uses the normalized point obtained by subset normalization
\cite[Lemma~2.32]{Zhou}. Hence the finite intersection property gives
the assertion for all lists.
\end{proof}

In applying the support test to a placement, first group any
co-located legs within each side. A leg at the root may use either
copy. If the condition already holds before grouping within a side,
it still holds afterwards. Indeed the independent local symmetries
on that side remain admissible operations after grouping, and the
opposite merged support does not change.

\subsection{A simultaneous contraction bound}

Given the local prices, every compatible extension to the union obeys
\begin{equation}\label{eq:contraction}
       H(T)\le H_X(G_B T)+H_Y(G_A T),
\end{equation}
where a merged leg is placed at the root. To see this, factor the
flattening through its rank $r$ as
$T=\sum_{j=1}^r a_j\otimes b_j$, with both families independent.
The tensors $\sum a_j\otimes e_j$ and $\sum e_j\otimes b_j$ are
equivalent to $G_B T$ and $G_A T$ by basis changes on the grouped
supports. Their product gives $T$ by contracting the two new legs
at the root.

Theorem~\ref{thm:wedge} attains \eqref{eq:contraction} for the entire
support class simultaneously. For a square invertible flattening
with local dimensions $q_i$ and sites $x_i$ this gives the exact price
\begin{equation}\label{eq:matrix}
                    H(T)=\sum_i d(x_i,o)\log_2 q_i .
\end{equation}
In fact the two grouped tensors are the wire products of
\S\ref{sec:algebra}. The same conclusion holds for all choices of
the invertible matrix in these dimensions.

For another family, let $S\subseteq A$ and $R\subseteq B$ be nonempty,
and let $M$ be any invertible $q\times q$ matrix. At this same point,
\begin{align}
    H\left(\sum_{i,j=1}^q M_{ij}\,e_i^{\otimes S}
                                  \otimes e_j^{\otimes R}\right)
      &=\bigl(\delta_X(S\cup\{o_X\})
                    +\delta_Y(R\cup\{o_Y\})\bigr)\log_2 q .
                    \label{eq:pairing}
\end{align}
Indeed each grouping reduces to a diagonal by dropping redundant
coordinates and changing basis on the grouped leg. These assertions
allow repeated locations and apply without restrictions on the
characteristic.

Finite iteration joins any tree of spaces along specified points.
The original tensor prices on each piece survive and a shared label
costs the sum of its costs projected to the pieces. This follows by
removing a leaf piece, collapsing the two complementary parts to
their junction in the respective projections, and inducting.
The same argument extends to an infinite simplicial tree of pieces
by finite unions and compactness.

\begin{corollary}[Domination on all tensors]\label{cor:dominated}
The point $h$ in Theorem~\ref{thm:opposite} can be chosen to satisfy
\[
                  h(T)\le f(T)^{1-t}g(T)^t
\]
for every nonzero $T$, with equality simultaneously on the stated support class.
\end{corollary}
\begin{proof}
For $0<t<1$, take the placement on $A\cup\{*\}$ given by $g_0$ with scale $t$, and that on $\{*\}\cup B$ given by $f_0$ with scale $1-t$. Glue at $*$ and then forget this site. Its removal leaves the full price one, since the two nonempty sides project onto both full lists. Thus the restriction is normalized. The contraction bound \eqref{eq:contraction} applied before removal gives the inequality on the original parties. Theorem~\ref{thm:wedge} gives equality on the prescribed family, including when some sites coincide. For $t=0,1$ take $f,g$ respectively.
\end{proof}

%% file: faces.tex
\section{The additive section of the profile region}

On a finite label set $V$ with $|V|\ge2$, let $\mathcal P(V)$
denote the attainable vectors $(\delta(S))_{S\subseteq V}$
normalized by $\delta(V)=1$.
\begin{theorem}[The additive section]\label{thm:section}
Let $V=X\cup Y$ with $X\cap Y=\{o\}$ and $|X|,|Y|\ge2$. Use the
projections of \S\ref{sec:glue}. For $\delta\in\mathcal P(V)$ put
\[
          \Delta=\delta(X)+\delta(Y)-1,\qquad
          h(S)=\delta(p_X S)+\delta(p_Y S).
\]
Then $\Delta\ge0$ and
\begin{equation}\label{eq:deficit}
                         0\le h(S)-\delta(S)\le2\Delta
                \qquad(S\subseteq V).
\end{equation}
The section $\Delta=0$ consists exactly of
\begin{equation}\label{eq:join}
  S\longmapsto t\alpha(p_X S)+(1-t)\beta(p_Y S),
  \quad 0\le t\le1,\quad
  \alpha\in\mathcal P(X),\quad\beta\in\mathcal P(Y).
\end{equation}
Moreover $h/(1+\Delta)$ lies in this section and differs from $\delta$
in sup norm by at most $2\Delta/(1+\Delta)$. Both estimates are sharp
for the given projection.
\end{theorem}

\begin{proof}
For $U\subseteq X\setminus\{o\}$ and $W\subseteq Y\setminus\{o\}$
write
\[
 m(U,W)=\delta(U\cup\{o\})+\delta(W\cup\{o\})
                             -\delta(U\cup W\cup\{o\}).
\]
By \eqref{eq:submod}, this is nonnegative. Enlarging $U$ increases
the first term at least as much as the last, again by
\eqref{eq:submod}. The same holds for $W$, so $m(U,W)\le\Delta$.
For $x\in U$ and $y\in W$, \eqref{eq:triple} gives
\[
      0\le\delta(\{x,y,o\})-d(x,y)\le m(\{x\},\{y\}).
\]
Adding $o$ to any set containing this pair costs no more by
\eqref{eq:submod}. For a set $S$ meeting both sides outside the
root, take $U=S\cap(X\setminus\{o\})$ and
$W=S\cap(Y\setminus\{o\})$. Then
\[
     h(S)-\delta(S)
       =m(U,W)+\delta(S\cup\{o\})-\delta(S)\le2\Delta .
\]
Both terms are nonnegative. If $S$ lies in a single side the
difference vanishes.

At $\Delta=0$ this forces the projected sum in \eqref{eq:join},
using subset normalization on the positive-scale restrictions.
A zero-scale restriction has all prices zero by the wire transport
bound. Conversely Theorem~\ref{thm:wedge} realizes every projected
sum, including the endpoints by collapse. At a general profile,
use the same gluing after dividing the two scales by $1+\Delta$.
The resulting profile is $h/(1+\Delta)$. Since $0\le\delta(S)\le1$,
\eqref{eq:deficit} gives the claimed estimate.

To check sharpness take a segment with $o$ at zero, with a label
$x\in X$ and $y\in Y$ both at $a\in(0,1]$, and a final label in $X$
at one. At $a=1$ the final label can be omitted. The segment system charges a set its diameter. Then
$\Delta=a$, $h(\{x,y\})=2a$ and $d(x,y)=0$. This gives equality
in both estimates.
\end{proof}

The scales of the two components can be read off by restriction,
as can each normalized profile of positive scale. Thus the section
is homeomorphic to the topological join of the two profile sets,
by compactness. Its convex hull is the exposed face with
$\delta(X)+\delta(Y)=1$ in the convex hull of $\mathcal P(V)$.
The sharpness statement in Theorem~\ref{thm:section} refers to the
specified construction and makes no assertion about metric projection
to the nearest point of that face.

%% file: range.tex
\section{Tree intervals and independent subtrees}\label{sec:range}

In a finite spanned tree each cyclic tour crosses every edge at least twice. Traversing every edge twice and listing the labels on their first visit yields a tour of length at most twice the tree length. Hence $L(S)$ is the length of the span of $S$ and $\delta(S)\le L(S)$ even if the particular spectral placement has no corresponding branch points. Together with \eqref{eq:zhou} this proves necessity in Theorem~\ref{th:interval}.

\begin{lemma}[Terminal edge]\label{lem:add}
For a scaled profile $\delta$, a label $j$ and a length $s\ge0$, the profile
\[
              \delta'(S)=\delta(S)+s\,\one_{\{j\in S,\ |S|\ge2\}}
\]
is attainable over the same field.
\end{lemma}
\begin{proof}
For at least two parties and $H=\delta(V)>0$, divide by $H+s$. This gives a convex combination of the original normalized profile and the singleton cut at $j$, with coefficients $H/(H+s)$ and $s/(H+s)$. Apply Vrana and Zuiddam \cite[Corollary~4.15, p.~37]{VZ} to all subsets of cardinality at least two. If $H=0$ use the singleton cut itself for a positive increment. The remaining cases are immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:interval}]
Subdivide the span at all marks, branch points and attachments to $K$. Give $K$ the system of Theorem~\ref{th:tree} and every remaining closed edge its segment system. Glue at the junctions by Theorem~\ref{thm:wedge}. Every pair keeps its distance. For a subset $S$ the projected price on an outside edge is the length of its intersection with the span of $S$, with an empty intersection contributing zero. Indeed projection of a path to a connected subtree either gives one point or keeps precisely the portion of the path in the subtree. Summing gives \eqref{eq:core}, including when the span misses $K$. The construction supplies prices on the whole tree.

For just the finite profile, Lemma~\ref{lem:add} suffices in place of gluing. Group labels by their projection to $K$. Process exterior edges outward. At each edge split off the downstream labels as one co-located party, then append the edge length at this party. A set pays for the edge exactly when it uses both sides. At the end separate any remaining coincident copies.

Take cores given by intersecting the tree with expanding closed balls centered at one point of the tree. Each projected distance varies continuously. So do $C$ and $L$, by compactness of the simplex and finiteness of the tours, respectively. The full cost runs from $L(V)$ to $C(V)$. In fact every subset cost is nonincreasing along this path. For nested cores, increasing the length of projected span by $s$ increases the optimum in \eqref{eq:treeq} by at most $s$, since each added split has coefficient at most one. Thus all intermediate prices are attained, with no continuous choice of the underlying spectral points required. The zero table admits no positive normalized realization by \eqref{eq:tour}.
\end{proof}

\subsection{A joint boundary with prescribed local costs}

What happens if several groups must each have a specified price? Here their spans may meet at unmarked junctions. The price lost from the maximum on each span must also be lost on the full tree.

\begin{theorem}[Independent subtrees]\label{th:packing}
Fix a finite tree table on $V$ and nonempty sets $S_1,\ldots,S_r$ whose spanned subtrees meet pairwise in at most one point. The possible tuples $(\delta(S_j))_j$ form the entire box
\[
                         \prod_{j=1}^r [C(S_j),L(S_j)] .
\]
For any prescribed tuple $(h_j)$ in this box the largest attainable $\delta(V)$ equals
\begin{equation}\label{eq:packing}
                    L(V)-\sum_{j=1}^r\bigl(L(S_j)-h_j\bigr).
\end{equation}
\end{theorem}
\begin{proof}
We may identify coincident labels. Ignore zero-length spans, which impose zero cost. For each span choose a core giving its prescribed cost by Theorem~\ref{th:interval}, retaining prices also at all attachment points. Decompose the rest into segments. Glue these pieces by Theorem~\ref{thm:wedge}. The projection of $V$ to the $j$th span contains $S_j$ and otherwise only points in its hull, whose insertion is free. Each remaining segment is spanned by the full list. This realizes the box and \eqref{eq:packing} simultaneously.

To prove optimality, consider any spectral realization of the wire table. For nonempty groups $A,B$ with spans meeting in at most one point, let $s$ be the length of the connector between their spans, zero if they meet. Take a pair $A'\subseteq A$ spanning the attachment point in the first span, and likewise $B'\subseteq B$. A singleton suffices for a singleton span. Such pairs exist since a finite tree hull is a union of paths between its marks. By the tour bound,
\[
                \delta(A'\cup B')\le L(A')+s+L(B').
\]
Adjoin $A$ and then $B$ by \eqref{eq:submod}. The subtracted intersection costs are at least $\delta(A')=L(A')$ and $\delta(B')=L(B')$, respectively. Hence
\[
                    \delta(A\cup B)\le \delta(A)+s+\delta(B).
\]
Since $L(A\cup B)=L(A)+s+L(B)$, the deficit $L-\delta$ is superadditive for this union. This argument uses only the marked distances.

Set aside all zero-length spans, whose deficits vanish. Order the remaining chosen subtrees from a root outward. More explicitly, subdivide the tree into these pieces and the remaining segments. The bipartite incidence graph of pieces and shared junctions is a tree. It is connected, and a cycle would give a closed walk traversing a positive-length path in each of several pieces without repeating an edge. Visit the pieces with parents before children. Each new chosen subtree meets the hull of all previously visited chosen subtrees in at most one point, since the latter lies in the connected union of preceding pieces. Apply superadditivity in this order and finally adjoin every missing label as a singleton. This proves the upper bound.
\end{proof}

For example, take two unit tripods joined at their centers by a segment of length $s$, marking only the six leaves. Each triple price can be chosen anywhere in $[8/3,3]$. Conditional on prices $u,v$ on the two triples, the largest full cost is $u+s+v$. More generally, any linear objective in these disjoint-subtree prices and the full cost, with nonnegative coefficient on the full cost, is maximized by substituting \eqref{eq:packing} and optimizing each interval separately.

%% file: overlap.tex
\subsection{When the spans overlap}\label{sec:overlap}

For a nonempty group $A$ write $H_A=\thull(A)$ and $D(A)=L(A)-\delta(A)$. A \emph{tripod} in this subsection has three arms of positive length. We distinguish prescribing only a wire table from prescribing a system on the tree itself. In the latter problem the prices must be compatible also at the junctions.

\begin{theorem}[Overlapping spans]\label{th:overlap}
Let $T$ be a real tree and let the groups be nonempty finite subsets.
\begin{enumerate}
\item If $H_A\cap H_B$ contains no tripod, every wire-table realization satisfies
\[
                 D(A\cup B)\ge D(A)+D(B).
\]
The two prices range independently over their intervals, even for systems on all of $T$. More generally a finite family has this independence whenever, in each span, all its intersections with the other spans together lie on a single path.
\item Require any collection of groups to have maximum price. For systems on $T$, a further triple $B$ has its entire interval available if none of the prescribed spans meets $H_B$ in a tripod. Otherwise it must have maximum price. At every feasible choice, for any finite $V\supseteq B$ the largest full price is $L(V)-D(B)$. One system attains these maxima simultaneously.
\end{enumerate}
In particular, two triples on $T$ have independent prices if and only if their spans have no common tripod.
\end{theorem}

\begin{proof}
For the first inequality it remains to treat an intersection that is a segment of positive length $l$. In each span choose a pair whose path contains that segment, by extending it at both ends to leaves. The two paths meet in exactly the segment. The same tour and submodularity argument as in Theorem~\ref{th:packing} gives
$\delta(A\cup B)\le\delta(A)+\delta(B)-l$. Subtract from $L(A)+L(B)-l$.

For the family assertion choose in each span $H_i$ a closed path $P_i$ containing the specified intersections, taking a point if there are none. Within $H_i$ grow a closed core $K_i$ from $P_i$ to $H_i$ by increasing the distance allowed from $P_i$. The initial cost is maximal since $C=L$ on a path. The final cost is minimal. Choose an intermediate core for the desired price. In each connected component of $\bigcup_i H_i$, use the union of the corresponding $K_i$ as a single core. It is connected, since every intersection is retained, and it meets $H_i$ in exactly $K_i$. For $x\in H_i$ the path to a point of $K_i$ lies in $H_i$ and first meets the union core in $K_i$. Thus the two projections agree there. Formula~\eqref{eq:core} gives all the chosen prices. For any extra finite list, mark also its sites inside each component and all attachment points of the connecting segments. Apply Theorem~\ref{th:interval} there with the same core, then glue the remaining segments as in Theorem~\ref{th:packing}. Compactness gives a system on $T$.

For the second assertion we use two properties. First, $D(B)\le D(A)$ whenever $H_B\subseteq H_A$. Indeed, inserting $B$ into $A$ is free. Starting with $B$, one can add $A$ at cost at most $L(A)-L(B)$ by free insertion on existing paths and transport along the new edges, once per edge. Second, if $H_B$ is a tripod of lengths $r_i$ and $H_A$ contains its initial arms of lengths $0<s_i\le r_i$, then
\begin{equation}\label{eq:arms}
                     D(A)\ \ge\ \min_i(s_i/r_i)\,D(B).
\end{equation}
In fact, contracting the three tips about their junction by the factor on the right gives a triple inside $H_A$. Its length scales exactly and its price is at most the same factor times $\delta(B)$ by convexity. This proves \eqref{eq:arms}. Any tripod in $H_A\cap H_B$ has this form, so $D(A)=0$ forces $D(B)=0$.

If no such intersection occurs, choose a core inside $H_B$ giving the desired price of $B$. Every prescribed group projects to a path or a point and therefore has maximum cost. Projection of the paths joining $B$ covers this core, so it is the hull of the projected triple. For $V\supseteq B$, the extra projected marks are therefore free. They change neither projected length nor projected minimum. Hence $D(V)=D(B)$, the smallest possible deficit. The same construction with a one-point core covers the forced-maximum case. Here \eqref{eq:core} works on all of $T$ by imposing it on finite spans containing $B$ and using compactness. Finally a genuine tripod has a nontrivial price interval by the formula for $J$. Thus a common tripod rules out independence.
\end{proof}

The necessity argument in part 2 only needs the junction and suitable shortened tips as auxiliary marked sites. Without these sites the pair table alone need not specify the geodesic junctions of an arbitrary spectral realization.

%% file: anchors.tex
\subsection{Triples with two fixed sites}\label{sec:rooted}

With two sites fixed, the obstruction in \eqref{eq:arms} describes an entire family of triples.

\begin{theorem}[Two fixed sites on a tree]\label{th:branches}
Fix distinct $a,b$ on a real tree $T$, set $c=d(a,b)$, and consider compatible price systems on all of $T$. For $x\notin[a,b]$ let $u_x$ be its projection on $[a,b]$, and put
\[
 r_x=d(x,u_x),\qquad D_x=c+r_x-\delta(\{a,b,x\}).
\]
Restrict to the components of $T\setminus[a,b]$ attached in the interior of $[a,b]$. The set of points there having $D_x=0$ is a union of these components, and every such union occurs. On the remaining components the triples may simultaneously be given their minimum prices.

More precisely, if $x,y$ belong to the same component and their paths from the segment share an initial length $s>0$, then
\begin{equation}\label{eq:overlap}
              D_y\ \ge\ (s/r_x)D_x,\qquad
              D_x\ \ge\ (s/r_y)D_y .
\end{equation}
For a finite list of such third sites, their prices can be chosen independently throughout the product of their intervals if and only if they belong to distinct components.
\end{theorem}

\begin{proof}
Two sites in the same component have the same projection and share a nontrivial initial path. Apply \eqref{eq:arms} in both directions, keeping the two common anchor arms. The price intervals are nontrivial, so one maximum and one minimum in the same component are incompatible.

Conversely include $[a,b]$ in a connected core. In a component with a specified third site $x$ keep the initial length $t$ of its path from the projection. Writing $u=d(a,u_x)$, the resulting deficit is
\[
      \left(\frac1u+\frac1{c-u}+\frac1t\right)^{-1},
      \qquad 0\le t\le r_x,
\]
taken as zero at $t=0$, by \eqref{eq:core}. This fills the interval independently in each component. To realize the specified maximum set, omit those components from the core and include every other component in full. The core formula holds also on an arbitrary real tree with such a core. Indeed restrict to the finite span of any requested sites together with $a,b$. Intersection with the core preserves their projections. Compactness and the finite intersection property as in \S\ref{sec:simult} give the entire system.
\end{proof}

The same independence criterion holds on a finite tree if the marked list includes the projections and the last points of the shared paths. Distances alone then put these marks on the required segments of any spectral extension. Without those marks an abstract tree table need not provide the same geodesic junctions.

\begin{proposition}[A junction with two different prices]\label{prop:angle}
In a spectral space let $o$ lie strictly between $a$ and $b$. Suppose $a,b,x$ and $a,b,y$ are nondegenerate metric tripods with this same marked junction $o$. If the first triple has maximum price and the second has minimum price, then
\[
                            d(x,y)^2\ge d(o,x)^2+d(o,y)^2 .
\]
No common path of the arms to $x,y$ is assumed.
\end{proposition}
\begin{proof}
Pass to the algebraic closure preserving the joint evaluations on these five sites by \cite[Lemma~2.3]{E}, and take a complete geodesic extension. Blow up at $o$ along the four fixed segments. Denote the unit-speed limiting rays by $a_t,b_t,x_t,y_t$. These are two metric tripods sharing their first two rays. Prices on the rays are homogeneous since radial convexity from the common origin gives a limit after division by the scale.

The first tripod retains its maximum on shortening any arm by transport, so it has maximum price at all positive radii in the limit. The second retains its minimum on simultaneous contraction of the three arms by convexity and homogeneity of $C$. Its limiting price is therefore minimal at one positive triple of radii. By \Mref, Proposition~8.1 it is minimal at every such triple. This use of the tripod principle is independent of the extraction in \S\ref{sec:disk}.

For any $t,s,R>0$ compare the two triples with common first two tips $a_R,b_R$. Transport and the formula for $J$ give
\[
 d(x_t,y_s)\ge 2R+t-J(R,R,s)
                =t-s+\left(2/R+1/s\right)^{-1}.
\]
Let $R$ tend to infinity to get $d(x_t,y_s)\ge t$. If $\theta$ is the Euclidean comparison angle of the original triangle $x,o,y$ at $o$, $\cat$ comparison before rescaling gives
\[
          t^2\le d(x_t,y_s)^2\le t^2+s^2-2ts\cos\theta.
\]
Letting $s\downarrow0$ at fixed $t$ gives $\cos\theta\le0$ as required.
\end{proof}

%% file: cycles.tex
\section{When a tour is almost tight}\label{sec:tour}

Here we work with the convex hull of the normalized profiles on $V$. Fix a cyclic order on $n=|V|\ge 3$ labels. For $\delta$ in that hull let $T(S)$ be half the length of the induced cycle on $S$, and put
\[
                         e=T(V)-1.
\]
A \emph{circular cut} splits the cyclic order at two gaps between consecutive labels. Its profile is one on sets meeting both parts and zero otherwise. It is spectral, by flattening rank across the split.

\begin{theorem}[Circular cuts]\label{th:tour}
The face $e=0$ is the simplex on the $\binom n2$ circular cut profiles. For any $\delta$ in the convex hull, with pair table $d$, there is an explicit profile in this face with table $\bar d$ satisfying
\begin{equation}\label{eq:round}
                d_{ij}\ \le\ (1+e)\bar d_{ij}\ \le\ d_{ij}+e.
\end{equation}
The resulting map fixes the face. Its pairwise error is at most $e/(1+e)$, sharp already for four labels. Write $\bar\delta$ for the output profile. For $|S|\ge2$ let $k$ count the gaps between successive members of $S$ that contain at least one omitted label. Then
\begin{equation}\label{eq:allround}
       |\bar\delta(S)-\delta(S)|
             \le \max(1,k/2)\,\frac{e}{1+e}.
\end{equation}
\end{theorem}

The decomposition of Kalmanson metrics into circular splits is classical, due to Christopher, Farach and Trick, see Chepoi and Fichet \cite[pp.~238--239]{CF}. Here the prices of the two arcs produce the required circular distances even away from equality.

\begin{proof}
The inequalities used below are linear in the profile, so \eqref{eq:submod}--\eqref{eq:tour} hold throughout the convex hull. First,
\begin{equation}\label{eq:inherit}
                  0\le T(S)-\delta(S)\le e
\end{equation}
for every subset. Indeed on deleting one site from a cycle of size at least three, the decrease in price is at most the cost of its triangle with its neighbors minus the joining chord, by \eqref{eq:submod}. By \eqref{eq:triple} this is at most the decrease in half-length. Iterate, noting that a pair has zero deficit.

For distinct $i,j$ write $[i,j]$ for the inclusive forward arc. Define a symmetric table $b$ with zero diagonal by
\[
               b_{ij}=\delta([i,j])+\delta([j,i])-1 .
\]
The arcs overlap in $\{i,j\}$, so $b_{ij}\ge d_{ij}$. The two induced tours together use one copy of the original cycle and two copies of the chord. Hence $b_{ij}\le d_{ij}+e$. For neighboring labels $b_{ij}=d_{ij}$.

Number the gaps by the preceding vertex, using cyclic indices. The coefficient of the cut at gaps $i,j$ in a symmetric zero-diagonal table $b$ is
\[
                 \lambda_{ij}
  =\tfrac12(b_{ij}+b_{i+1,j+1}-b_{i,j+1}-b_{i+1,j}).
\]
Indeed this functional equals one on the indicated cut metric and zero on each other circular cut metric. Counting dimensions gives a basis. For our $b$, twice this coefficient is the sum of
\[
 \delta([i,j])+\delta([i+1,j+1])-\delta([i,j+1])-\delta([i+1,j])
\]
and the term with $i,j$ exchanged. An arc of zero steps is a singleton, one of $n$ steps is $V$. This convention also gives the correct expression when the gaps are adjacent. Each term is nonnegative by \eqref{eq:submod}, since the two intervals on the positive side overlap and their intersection contains the shorter interval.

Each cut has half-length one in this order, so $\sum_{i<j}\lambda_{ij}=1+e$. The mixture with coefficients $\lambda_{ij}/(1+e)$ gives \eqref{eq:round}, hence $|\bar d_{ij}-d_{ij}|\le e/(1+e)$. At equality $e=0$, \eqref{eq:inherit} forces every subset price from the pair table, so the mixture recovers the entire input profile. Conversely each of these cuts has $e=0$ and they are independent already on the pairs. For sharpness take the cut separating alternate vertices of a four-cycle. Then $e=1$ and opposite vertices at distance zero have $\bar d_{ij}=1/2$. Mixing with a singleton cut at a third vertex gives sharpness for every $0\le e\le1$.

Write $e_U=T(U)-\delta(U)$. For consecutive $i,j$ in the induced order on $S$, the arc $[j,i]$ contains $S$. The deletion argument gives $e_{[j,i]}\ge e_S$, so
\[
              b_{ij}-d_{ij}=e-e_{[i,j]}-e_{[j,i]}\le e-e_S .
\]
Only the $k$ indicated gaps can contribute. The induced half-length for $b$ is $(1+e)\bar\delta(S)$, and hence
\[
 0\le (1+e)\bar\delta(S)-\delta(S)
         \le e_S+\tfrac{k}{2}(e-e_S)\le \max(1,k/2)e .
\]
Since $\delta(S)\in[0,1]$, this proves \eqref{eq:allround}.
\end{proof}

The larger constant can be necessary even at a single spectral point. Take the minimum system of Theorem~\ref{th:tree} on a unit tripod. Alternate its three tips with three copies of its junction around a six-cycle. Before normalizing, the full cost is $8/3$ and the half-length is three. For $S$ the three copies of the junction, every pair has arc prices one and two, hence unnormalized $b_{ij}=1/3$. Thus $\delta(S)=0$, $e=1/8$ and $\bar\delta(S)=1/6$ after normalization. This attains \eqref{eq:allround} for $k=3$. No optimality for larger $k$ is asserted.

For a single spectral point, saturation thus forces $\delta(S)=L(S)$ for all $S$. The order is shortest on every subset, the master-tour property of Deineko, Rudolf and Woeginger \cite{DRW}. The simplex assertion uses convexification. For instance the equal mixture of the two cuts splitting a four-cycle into adjacent pairs gives side lengths $1/2$ and both diagonals one. This contradicts the $\cat$ squared quadrilateral inequality, so no single spectral point yields that table.

%% file: four.tex
\section{Four sites and planar rigidity}
\label{sec:four}

\begin{theorem}[Four-site boundary]\label{thm:four}
Let $d$ be a nonzero pseudometric on four labels. Over every field
the following conditions are equivalent.
\begin{enumerate}
\item The metric quotient embeds isometrically in a $\cat$ space.
\item A single scaled spectral point has pair table $d$, full
diagonal price $L(V)$, and every triple price equal to half its
perimeter.
\item Some scaled spectral point has pair table $d$.
\end{enumerate}
Thus among normalized four-site tables with minimum cyclic tour
length two, the attainable ones are exactly those admitting a
$\cat$ realization.
\end{theorem}

The implication (2) to (3) is immediate. The implication (3) to (1)
is the spectral $\cat$ realization theorem
\cite[Theorem~4.3]{E}, also summarized in
\cite[Theorem~3.15]{Zhou}. For the constructive direction we will use
two ingredients. In the Euclidean plane the shared-label cost can be
taken to be half the perimeter of the convex hull, with a segment
costing its length \cite[Theorem~1.1]{E}. By Lemma~\ref{lem:add}, given scaled costs $\delta$ we can append
\begin{equation}\label{eq:terminal}
             u\,\one_{\{i\in S,\ |S|\ge2\}}
\end{equation}
to the price of every $S$ simultaneously. This adds a terminal edge of length $u\ge0$ to the site $i$.

For the scalar test we use the classical four-point comparison, cf. Toyoda \cite[Theorems~1.3 and 1.7]{Toyoda}. The spectral upper boundary is the additional assertion.

\subsection{The interval for two diagonals}

Take a shortest cyclic order $a,x,b,y,a$ and write
\[
 \begin{gathered}
  A=d(a,x),\quad B=d(b,x),\quad C=d(a,y),\quad D=d(b,y),\\
                          c=d(a,b),\qquad z=d(x,y).
 \end{gathered}
\]
If labels coincide, use the Euclidean realization of the remaining
triangle, duplicating each repeated label. The minimum tour length is
unchanged on deleting a repeated label, by shortcutting and then
reinserting it next to its original. We may therefore suppose $c>0$.
Define
\[
          t_x=(A-B+c)/2,\qquad h_x=(A+B-c)/2,
\]
and define $t_y,h_y$ by replacing $A,B$ with $C,D$.
Each $t_i$ lies in $[0,c]$ and each $h_i$ is nonnegative.
Comparison with the other two tours gives
\begin{equation}\label{eq:zmin}
          z\ge z_0=\max(A+D,B+C)-c=h_x+h_y+|t_x-t_y|.
\end{equation}
On the other hand $\cat$ comparison at the point a fraction $u$ of
the way along the segment $ab$ gives
\begin{align}
 z&\le z_1=\min_{0\le u\le1}\bigl(R_x(u)+R_y(u)\bigr),\label{eq:zmax}\\
 R_x(u)&=\sqrt{(1-u)A^2+uB^2-u(1-u)c^2},\nonumber\\
 R_y(u)&=\sqrt{(1-u)C^2+uD^2-u(1-u)c^2}.\nonumber
\end{align}
Indeed the two terms bound the distances from $x,y$ to that point.
Equivalently \eqref{eq:zmax} is the weighted quadrilateral inequality
for this ordering after optimizing the second parameter, since
$\inf_{0<v<1}(R_x^2/v+R_y^2/(1-v))=(R_x+R_y)^2$.

We now prove sufficiency of the entire interval
$z_0\le z\le z_1$ assuming just the triangle inequalities for the two
triples $a,b,x$ and $a,b,y$.

\subsection{From the segment to a planar quadrilateral}

\begin{proof}[Proof of the constructive direction]
When $z=z_0$, start with the base segment $[0,c]$ and sites at
coordinates $t_x,t_y$, together with the two endpoints. Append
lengths $h_x,h_y$ to the designated labels by
\eqref{eq:terminal}. This produces exactly the required distances.
The full label costs $c+h_x+h_y=(A+B+C+D)/2$. Each triple attains
half its perimeter, since this is true on a line and the terminal
operation adds the same amount to either side.

Suppose $z_0<z<z_1$. For $s\in[0,1]$ form two Euclidean comparison
triangles on the common base $[0,c]$, with tips $x_s,y_s$ in
opposite closed half-planes. Their respective distances to the two
endpoints are
\[
  \begin{array}{c|cc}
          &a&b\\ \hline
    x_s   &t_x+s h_x&c-t_x+s h_x\\
    y_s   &t_y+s h_y&c-t_y+s h_y .
  \end{array}
\]
These triangles exist by $0\le t_i\le c$ and $h_i\ge0$. The tips
depend continuously on $s$, even at a degenerate triangle. Define
\[
  F(s)=(1-s)(h_x+h_y)
       +\min_{0\le v\le c}\bigl(|x_s-(v,0)|+|y_s-(v,0)|\bigr).
\]
By compactness $F$ is continuous, with $F(0)=z_0$ and $F(1)=z_1$.
Choose $s$ so that $F(s)=z$. At $v=0,c$ the two values, including
the initial term, are always $A+C$ and $B+D$. Both are at least
$z_1$. Thus the minimizing $v$ is interior. The sum of distances is
convex along the entire supporting line, so this interior minimum
is a global minimum on that line. Because the tips lie on opposite
sides, the minimum equals $|x_s-y_s|$. Equality in the triangle
inequality places the minimizing point on the segment $[x_s,y_s]$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,baseline=0pt,
       point/.style={circle,fill=ink,inner sep=1.45pt,outer sep=1.6pt},
       base/.style={draw=quiet,line width=.62pt},
       rim/.style={draw=ink,line width=.95pt},
       pend/.style={draw=rust,line width=1.65pt},
       every node/.style={font=\small}]
   \foreach \shift/\s/\cap in {0/0/{The lower endpoint},146/.48/{An intermediate core},292/1/{The comparison tips}} {
     \begin{scope}[shift={(\shift,0)}]
       \pgfmathsetmacro{\tipx}{36-3*\s}
       \pgfmathsetmacro{\tipy}{sqrt((36+12*\s)^2-\tipx^2)}
       \coordinate (a) at (0,0);
       \coordinate (b) at (96,0);
       \coordinate (x) at (\tipx,\tipy);
       \coordinate (y) at (96-\tipx,-\tipy);
       \coordinate (X) at (\tipx,\tipy+12-12*\s);
       \coordinate (Y) at (96-\tipx,-\tipy-12+12*\s);
       \draw[base] (a)--(b);
       \draw[rim] (a)--(x)--(b)--(y)--cycle;
       \draw[draw=quiet,dashed,line width=.65pt] (x)--(y);
       \draw[pend] (x)--(X) (y)--(Y);
       \foreach \p in {a,b,x,y} \node[point] at (\p) {};
       \node[point,fill=rust] at (X) {};
       \node[point,fill=rust] at (Y) {};
       \node[left=2pt] at (a) {$a$};
       \node[right=2pt] at (b) {$b$};
       \node[above=2pt,text=rust] at (X) {$x$};
       \node[below=2pt,text=rust] at (Y) {$y$};
       \node[text=quiet,font=\footnotesize] at (48,-63) {\cap};
     \end{scope}
   }
\end{tikzpicture}
\caption{The anchors stay fixed. The vertical segments represent the
remaining terminal lengths. The dashed diagonal joins the two
planar tips. From left to right $s=0,0.48,1$. Here
$c=96$, $t_x=36$, $t_y=60$ and $h_x=h_y=12$.}
\label{fig:pendants}
\end{figure}

The diagonals meet, so $a,x_s,b,y_s$ are in weakly convex order.
A tip on an edge is allowed. If all points are collinear, the two
diagonal intervals intersect and this tour has twice the diameter.
In each case the planar spectral price of the full label equals
half this cyclic perimeter. Attach the remaining terminal lengths
$(1-s)h_x,(1-s)h_y$. The four anchor distances become $A,B,C,D$
and the cross distance becomes $F(s)=z$. The full price increases
by the sum of the two lengths. Each triple price increases by the
sum of its included lengths. All the required equalities follow.

Finally, if $z=z_1>z_0$, approach $z_1$ from below. Choose a convergent subsequence of the resulting $(s,v)$ in $[0,1]\times[0,c]$. The diagonal intersection equality and all the length identities pass to the limit. This gives the same planar construction, allowing the crossing to be at an endpoint.
\end{proof}

\begin{corollary}[Two common anchors]\label{cor:two}
Prescribe two triangles $a,b,x$ and $a,b,y$ with common side
$c>0$ and with each label price equal to half its perimeter. Impose
\[
              \delta(\{a,b,x,y\})+c
                     =\delta(\{a,b,x\})+\delta(\{a,b,y\}).
\]
The feasible cross distances $d(x,y)$ form exactly the interval
$[z_0,z_1]$ of \eqref{eq:zmin}--\eqref{eq:zmax}. They can all be
realized with both remaining triple prices at half perimeter.
\end{corollary}

\begin{proof}
Equality fixes the full price at $(A+B+C+D)/2$. All tours give upper
bounds, so the chosen one must be shortest. Now use
\eqref{eq:zmin}, \eqref{eq:zmax} and the construction.
\end{proof}

For example, when $c=1$ and $A=B=C=D=1/2+h$, the interval is
\[
                           2h\le z\le2\sqrt{h+h^2}.
\]
Thus even with the five local distances and both local
shared-label profiles fixed, a linear objective of either sign on
the last edge can distinguish the endpoints. No extension of
prescribed arbitrary tensor evaluations on the two triangles is
asserted here.

\subsection{When the price is forced}

\begin{corollary}[Planar rigidity]\label{cor:rigidfour}
If a four-site table is the Euclidean metric of the vertices of a strictly convex quadrilateral, its entire shared-label profile is forced in every spectral realization. The only full price is $L(V)$, and all triples cost half their perimeters. This applies in particular at $z=z_1$ when the two comparison triangles are nondegenerate and the minimizing parameter in \eqref{eq:zmax} is interior.
\end{corollary}
\begin{proof}
Work in a complete $\cat$ spectral extension. Write $p$ for the point of $[a,b]$ at the parameter of the Euclidean diagonal crossing. The two comparison distances to $x$ and $y$ sum to the prescribed $z$. Therefore equality holds in both comparisons and in the triangle inequality through $p$. The point $p$ lies inside both diagonals, at the Euclidean fractions. Interchanging the diagonals gives the other two comparison equalities.

Each of the four triangles now has equality of the distance from a vertex to an interior point of its opposite edge, so it is flat \cite[II.2.9--10, pp.~180--181]{BH}. In particular the four corner angles agree with the Euclidean ones. Their sum is $2\pi$, and the flat quadrilateral theorem \cite[II.2.11]{BH} identifies the convex hull with the Euclidean polygon. Apply Lemma~\ref{lem:patch}. In the last assertion an interior minimum for opposite comparison tips forces the two diagonals to cross in their interiors, as in the construction.
\end{proof}

The rectangle case of the geometric filling argument also appears in \Eref, \S4.4, pp.~22--23. A triangulation gives a broader consequence.

\begin{theorem}[Planar tables]\label{thm:planar}
Let a finite planar table have a convex hull with at least four extreme points, or a triangular hull with a marked point in the relative interior of a side. In every spectral realization, each shared label costs half the perimeter of its own convex hull. The full price equals $L(V)$ exactly when all marks are on the boundary of the full hull.
\end{theorem}

\begin{proof}
In the first case triangulate the polygon from a single extreme vertex. Each fan triangle is flat by the quadrilateral argument applied with any fourth extreme vertex. The flat triangles give a continuous map from the planar hull into the spectral extension, since the maps agree along common geodesics. Each two adjacent triangles together map isometrically by the same quadrilateral argument. Any straight segment is therefore mapped to a local geodesic. Away from the fan vertex one meets at most two neighboring triangles locally, and the fan vertex can only be an endpoint. Hence it is a geodesic, and the polygon is isometrically embedded. In the triangular case the marked point lies on its prescribed side by distance equality. Its distance to the opposite vertex gives equality in comparison, so the whole triangle is flat.

Every additional mark $x$ in a filled triangle must be at its specified planar position $x_*$. Indeed write $x_*=\sum_i\lambda_i v_i$ in barycentric coordinates at the triangle's vertices. Applying squared-distance convexity first on an edge and then from the opposite vertex gives
\[
 d(x,x_*)^2\le
 \sum_i\lambda_i d(x,v_i)^2-
 \sum_{i<j}\lambda_i\lambda_j |v_i-v_j|^2=0.
\]
The last equality is the Euclidean variance identity for the given distances. Lemma~\ref{lem:patch} now determines all prices. A tour on the extreme points has least length precisely in boundary order, since a crossing can be strictly shortened. In a tour of that length on all marks the portion between successive extremes must be straight. This is possible exactly for boundary marks.
\end{proof}

For the unit square the full price is thus two, whereas $C(V)=1+1/\sqrt2$ by uniform mass. The normalized table obtained by dividing these distances by $C(V)$ satisfies both inequalities in \eqref{eq:sandwich} for the full price one and embeds in the plane, yet is impossible. By compactness the exclusion persists for sufficiently small perturbations of that normalized table.

The hypothesis about the planar table matters. An equilateral triangle of side one and its center have a second metric model, the star with three arms $1/2$ and one arm $1/\sqrt3-1/2$. In the planar model the full label costs $3/2$, while the tree admits every full price in $[4/3,1+1/\sqrt3]$. For the lower endpoint the uniform law on the triangle is maximizing, since the center has potential $1/\sqrt3<2/3$.

\subsection{Why the tour bound changes at five sites}

Take a unit square and its center. The shortest cyclic tour has
length $3+\sqrt2$, since the tour uses three pairs of corners and
two center edges, and this lower bound is attainable. In every
spectral placement with those distances, adding the center to a
diagonal costs zero by \eqref{eq:triple}. It costs zero on the full
square by \eqref{eq:submod}. The full price is therefore exactly
two by Corollary~\ref{cor:rigidfour}. Since
$2<(3+\sqrt2)/2$, the upper-boundary assertion of
Theorem~\ref{thm:four} fails already for five Euclidean sites.

%% file: conversion.tex
\section{Exposed profiles and conversion of shared labels}\label{sec:applications}

\subsection{An exposing functional}

One linear functional can force the entire minimum profile of a branching tree. Let $d^0$ be a finite tree table normalized by $C_{d^0}(V)=1$. For every subset $S$ of size at least three choose any maximizing probability $p^S$ in \eqref{eq:C} for this table. Let $\mathcal P$ be the ordered triples of distinct labels $i,j,k$ satisfying $d^0_{ij}+d^0_{jk}=d^0_{ik}$. On a normalized set profile $h$ write $d_{ij}=h(\{i,j\})$. Consider
\begin{equation}\label{eq:expose}
 \sum_{|S|\ge3}\big(Q_d(p^S)-h(S)\big)
    -\sum_{(i,j,k)\in\mathcal P}(d_{ij}+d_{jk}-d_{ik})
    -\sum_{\substack{i<j\\d^0_{ij}=0}}d_{ij}.
\end{equation}

\begin{corollary}\label{cor:expose}
Suppose the span of $d^0$ has at least three leaves. Then \eqref{eq:expose} exposes $h(S)=C_{d^0}(S)$ in the convex hull of the spectral set profiles over every field.
\end{corollary}
\begin{proof}
Each term is nonpositive by \eqref{eq:zhou} and the metric inequalities. Theorem~\ref{th:tree} gives zero. In any maximizing profile, collapse the prescribed repeats, whose distances must vanish. On a triple with all three target arms positive the maximizing mass is positive in every coordinate and strictly below $1/2$. The same mass must maximize for the new distances. The stationary equations for its new arms $\alpha_i=(d_{ij}+d_{ik}-d_{jk})/2$ force $\alpha_i(1-2p_i)$ to be constant. Thus the new triple is proportional to the old one, allowing a zero factor. All triples of distinct leaves have positive arms, and overlap on pairs forces one common proportion for the entire leaf metric.

For an interior mark $x$, remove $x$ from the span. If there are at least three components, distances to leaves in three different components are determined by the three path equalities through $x$. If there are two components, one contains two distinct leaves $i,j$. The triple $x,i,j$ has all arms positive and its proportion is fixed by $i,j$. In both cases all remaining distances from $x$ to leaves follow from path equalities through $x$. Distances between interior marks are then fixed by placing both on a path between leaves. This proves proportionality of the entire table. The full-set term and $h(V)=1$ fix the proportion to one, and all other terms fix $h(S)$. The same argument works on convex mixtures, or simply apply uniqueness to each constituent.
\end{proof}

If only wire prices are to be determined, the first sum needs only the full label and the triples. The hypothesis on branching is meaningful. For a segment, interior labels can move while keeping the length fixed and preserving their order.

\subsection{Several independent supplies on a tree}\label{sec:supplies}

Fix a field and at least two parties. All rates are nonnegative reals. A supply of rate $b_A$ means $\lfloor N b_A\rfloor$ copies of $B_A$ at block length $N$. A conversion is a restriction by local linear maps from the product of supplies to the product of demands, allowing $o(N)$ extra full labels on the supply side.

For related comparison and rank budgets see \cite[Proposition 2.33 and \S6.3]{Zhou}. The criterion for any two lists of rates $b,w$ to admit this conversion is
\begin{equation}\label{eq:dual}
           \sum_A b_A\delta(A)\ge\sum_A w_A\delta(A)
                     \quad\text{at every normalized spectral point}.
\end{equation}
Necessity follows by dividing prices by $N$. For sufficiency take an integer block size $m$ and round all $mb_A,mw_A$ down. With $t$ label types in total, supply $t$ more full labels to preserve the inequality. Apply Strassen's spectral duality \cite[Theorem 2.15]{Zhou} to these fixed integral tensors. For $N=qm+r$, $0\le r<m$, use $q$ copies with $o_m(q)$ further full labels. The rounded original supplies suffice, and at most $qt+O_{m,w}(1)$ more full labels provide the demand lost to rounding. The limsup of the least overhead divided by $N$ is at most $2t/m$ for every $m$ and hence zero.

Let $T$ now be a finite combinatorial tree with vertex set $V$. Every vertex is a party, possibly with no incident demand. Supply its edges at rates $c_e$ and any additional labels at rates $b_A$, possibly on overlapping sets $A$. Demand wires at rates $W_{ij}$ for unordered pairs of vertices. For each edge let $S_e$ be either side of its split and $W(\partial S_e)$ the total demand crossing it. Put
\[
       s_e=W(\partial S_e)-c_e,\qquad
       K_A(\ell)=4\max_{p\in\Delta(A)}
                   \sum_e\ell_e p(S_e)(1-p(S_e)),
\]
extending probabilities by zero off $A$. Either orientation gives the same values.

\begin{theorem}\label{th:resource}
The following equivalent tests are necessary for conversion over every field.
\begin{enumerate}
\item For every vector of nonnegative lengths $\ell$,
\begin{equation}\label{eq:length}
                 \sum_e s_e\ell_e\le\sum_A b_A K_A(\ell).
\end{equation}
\item There exist $p^A\in\Delta(A)$ for all positive-rate labels such that
\begin{equation}\label{eq:mass}
             s_e\le\sum_A 4b_A p^A(S_e)(1-p^A(S_e))
                    \qquad\text{for all }e .
\end{equation}
\end{enumerate}
Conversion follows if the probabilities in \eqref{eq:mass} can be chosen with
\begin{equation}\label{eq:residual}
           W_{ij}\ge\sum_A 4 b_A p^A_i p^A_j
                        \qquad(\{i,j\}\notin E(T)).
\end{equation}
In particular either test is exact throughout the region
$W_{ij}\ge\sum_{A\supseteq\{i,j\}} b_A$ on the nonedges. No lower bound on the demand along tree edges is needed.
\end{theorem}
\begin{proof}
With lengths $\ell$ apply Theorem~\ref{th:tree} and \eqref{eq:treeq}. All label prices $K_A(\ell)$ are attained together with the tree distances. Apply \eqref{eq:dual} at this common scale and sum edge by edge to obtain \eqref{eq:length}. The zero tree is automatic.

For each tuple $p=(p^A)$ let $u_e(p)$ denote the right side of \eqref{eq:mass}. The set of vectors bounded above coordinatewise by some $u(p)$ is closed by compactness of the product of simplices and convex by coordinatewise concavity. Its support function is infinite in any direction with a negative entry. For $\ell\ge0$ it equals $\sum_A b_A K_A(\ell)$, since the masses can be chosen independently. Separation gives the equivalence. In particular \eqref{eq:mass} is a second-order cone feasibility test, by $4x(1-x)=1-(2x-1)^2$.

Finally write $R_{ij}=W_{ij}-\sum_A4 b_A p_i^A p_j^A$. By \eqref{eq:residual} the negative terms, if any, are on tree edges. In every spectral pseudometric the triangle inequality along each demand path gives
\[
               \sum_{i<j}R_{ij}d_{ij}
        \le\sum_{e}R(\partial S_e)d_e
        \le\sum_e c_e d_e.
\]
The first step is an identity on any edge with a negative coefficient. The second uses \eqref{eq:mass}. Add \eqref{eq:zhou} with weights $b_A$ and apply \eqref{eq:dual}. The rate-only hypothesis suffices since $4p_i^A p_j^A\le1$.
\end{proof}

Testing the given tree alone does not suffice for arbitrary demands. On the path $1$--$2$--$3$ supply each edge at rate $1/10$ and a full label at rate $19/10$. Demand all three wires at unit rate. Then $s_e=19/10$ on both edges and $K_V(\ell)=\ell_{12}+\ell_{23}$, so \eqref{eq:length} holds with equality. All cut tests pass since every nontrivial cut meets at least one path edge and has demand two. The equilateral triple of normalized pair prices $3/4$ instead requires a full-label rate of at least $(3-2/10)3/4=21/10$.

\subsection{A signed graph objective that requires many branches}

Consider a hub $0$ and $n\ge2$ leaves. Supply wires from the hub to each leaf at rate $a$ and a shared label on all the leaves at rate $b$, optionally also including the hub. Demand unit wires on every leaf pair. Then
\begin{equation}\label{eq:hub}
                        b_{\min}=\frac{n^2}{4}
                       \left(1-\frac{a}{n-1}\right)_+.
\end{equation}
For $a<n-1$, take uniform mass on the leaves. It covers $1-a/(n-1)$ of each leaf-pair demand at the indicated $b$. The residual rates use exactly the available hub wires, so Theorem~\ref{th:resource} applies. For $a\ge n-1$ routing alone suffices. Conversely test the star of unit arms from Theorem~\ref{th:tree}. The leaf distances are two and their common label costs $4(1-1/n)$, unchanged on adding the hub. Substitution gives the lower bound.

When $0<a<n-1$ and $n\ge3$, the signed wire objective
\[
          \sum_{1\le i<j\le n}d_{ij}-a\sum_{i=1}^n d_{0i}
\]
has exactly one maximizing normalized wire table. Indeed write $D$ for the first sum and $R$ for the sum of hub distances. The inequalities $D\le n^2/4$ and $D\le(n-1)R$ must both be tight at \eqref{eq:hub}. Thus $d_{ij}=r_i+r_j$ on leaves, with $r_i=d_{0i}$. The uniform leaf distribution maximizes \eqref{eq:C}, so all leaf row sums $R+(n-2)r_i$ agree. Hence $r_i=n/[4(n-1)]$. Any realizing tree must have at least $n$ directions at the hub. For $n=2$ the hub can lie anywhere on the segment. 
\para{The role of the signs.}
For $w\ge0$ let $L_3(w)$ denote the maximum of $\sum_{i<j}w_{ij}d_{ij}$
on normalized spectral tables with at most three sites. The maximum on
normalized spectral tree tables is exactly $L_3(w)$.
Indeed \eqref{eq:zhou} puts every such tree in the two-tree bound of
Wang et al.\ \cite[Proposition~3 and Theorem~4]{Wang}, and their
three-block optimizer is itself a tree. For graphs see also the explicit
tripods of Tomar \cite[Lemma~8.5]{Tomar}. This comparison gives no
upper bound of $L_3(w)$ on unrestricted spectral tables.

For $n=4$ and $a=1$, deleting a perfect matching makes the positive
support $K_4$ bipartite. Including the negative spokes gives $K_5$.
The normalized maximum of $D-R$ is $8/3$, but on at most three sites
it is $9/4$. Indeed two leaves coincide. Deleting one copy $x$ leaves
sums $D',R'$ with $D-D'\le R'+d_{0x}$ by routing to the two other
leaves through the hub. Thus $D-R\le D'\le9/4$ by uniform mass.
Equality holds with two leaves at the hub and the other two forming
with it an equilateral triangle of side $3/4$, at its minimum price.

\subsection{Two six-party tests}\label{sec:six}

Consider five leaves and a hub. The positive wire support is now $K_5$,
which requires four edge deletions to become bipartite. A price test \emph{passes} if the price of the supply is at least that of the demand. Write $R$ for the sum of the five spoke distances, $D$ for the sum of the ten leaf-pair distances, $H$ for the full-label price and $T$ for the sum of the ten leaf-triple prices.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Rate per copy&First test&Second test\\
\midrule
Wires on each spoke&2&2\\
Labels on each leaf triple&0&1\\
Labels on all six parties&3&1\\
Wires demanded on each leaf pair&1&2\\
\midrule
Exact minimum full-label rate&$25/8$&$25/24$\\
\bottomrule
\end{tabular}
\end{center}

The first value follows from \eqref{eq:hub}. For the second instance, allow $c$ labels per leaf triple. The exact minimum full-label rate is
\[
                \frac{25}{4}\left(\frac32-\frac{4c}{3}\right)_+ .
\]
Indeed uniform mass on each triple supplies $4c/3$ of each pair demand, since each pair belongs to three triples. Routing along spokes provides another $1/2$. Each full label supplies $4/25$ per pair at uniform mass on the five leaves. Discarding any surplus gives the upper comparison. For necessity, the unit five-star in Theorem~\ref{th:tree} has
\[
                    D=20,\qquad R=5,\qquad H=16/5,\qquad T=80/3
\]
in one price system. Substitution gives the formula. Both integer instances therefore fail to convert.

\begin{proposition}\label{pr:tests}
Both instances pass each of the following tests and their convex mixtures.
\begin{enumerate}
\item Nonnegative sums of cut profiles, in particular Euclidean mean-width profiles.
\item Spectral profiles with leaf distances spanned by a tree with at most four terminal points.
\item Spectral profiles with any two coincident parties.
\end{enumerate}
Consequently both conversions are possible over every field after
any merger of two or more parties, with the sublinear overhead
of \S\ref{sec:supplies}.
\end{proposition}
\begin{proof}
On a nontrivial cut separating $k$ leaves from the hub, $D-2R=k(3-k)\le2$. Each triple price equals half its perimeter, so $T=3D/2$. Since $D\le4R$ by the triangle inequality, the second test passes too. These are linear comparisons. Euclidean width is an integral of cuts by thresholding the projected coordinates. Over $\mathbb C$ the same cut computation applies to the noncrossing upper quantum functionals of \cite[Theorems 6.6 and 6.8]{VZ}. Indeed the relevant grouped support for any shared label is either a line or, at a crossing split, spanned by the two constant strings. Simultaneous swaps and compensated signs act irreducibly on that span, as in \cite[Corollary 4.15]{VZ}. Thus its log value is the weighted sum of the indicators of crossing splits.

\para{Deleting one leaf.}
Write $D',R'$ for the sums after deleting a leaf $x$, keeping the
original full price $H$. Routing through the hub gives $D'\le3R'$,
and uniform mass on the four remaining leaves gives $D'\le4H$.

If a leaf coincides with the hub, take it as $x$. Then $D=D'+R'$
and $R=R'$. The six triples through $x$ cost at least $D'$ in total
by deletion. The other four cost at least $8D'/9$ by uniform mass,
since each pair occurs twice. Hence
\[
 D-2R=D'-R'\le8H/3,\qquad
 2D-2R-T=2D'-T\le D'/9\le4H/9.
\]
Both bounds are sharp on the minimum unit four-star with $x$ at
the hub, where $(D,R,H,T)=(16,4,3,68/3)$.

Otherwise, in cases 2 and 3 choose a leaf $x$ separating the remaining
four into nonempty groups $A,B$ so that
$d_{ix}+d_{xj}=d_{ij}$ for all $i\in A$, $j\in B$.
For a repetition take the other copy as a singleton group. With
distinct leaves, one of the five marks is nonterminal in their span.
Take this mark as $x$ and partition the components at $x$ into two
groups. For one cross pair $i,j$ use $d_{ij}\le d_{0i}+d_{0j}$.
Route the other two distances from $x$ through the hub. Thus
\[
 D-D'\le R'+2d_{0x},\qquad D-2R\le D'-R'\le8H/3.
\]
Equality holds on the minimum unit four-star with a repeated tip,
where $(D,R,H)=(18,5,3)$.

\para{The second test in the remaining cases.}
We show that
\begin{equation}\label{eq:strong}
                            2T\ge3D-R .
\end{equation}
Then $2D-2R-T\le(D-3R)/2\le D/8\le25H/32$ by routing and uniform
mass on all five leaves.

For a leaf triple $S$, write $L_S$ for its half-perimeter. Put $\Delta=T-4D/3=\sum_S(\delta(S)-8L_S/9)$. All its summands are nonnegative by \eqref{eq:zhou}. We need $\Delta\ge D/6-R/2$. For groups of size two the four spanning triples through $x$ are collinear and cost at least their half-perimeters. Thus $\Delta\ge(2/9)\sum_{i\ne x}d_{ix}\ge D/18$ by routing through $x$, sufficient since $R\ge D/4$.

Otherwise take $A=\{i\}$ and write $t=d_{ix}$, $U=\sum_{j\in B}d_{xj}$ and $L=L_B$. Then $D=4t+2U+2L$. With $C=\sum_{j\in B}d_{0j}$ one has
\[
               C\ge L,\quad C+3d_{0i}\ge3t+U,\quad C+3d_{0x}\ge U .
\]
Consequently $R\ge t+(2U+L)/3$ and $D/6-R/2\le(t+L)/6$. The three collinear triples through $i,x$ give $\Delta\ge(3t+U)/9$. On each triple $x,j,k$ with $j,k\in B$ also test masses
$(1/6,5/12,5/12)$. Relative to uniform mass the three arm
coefficients change by $-1/3,1/12,1/12$. The last two arms sum
to $d_{jk}$ and the first arm sums over these triples to $U-L$.
Averaging the new bound with two copies of the uniform bound gives
\[
        \Delta\ge (3t+U)/9+\tfrac13\bigl(-(U-L)/3+2L/12\bigr)
                 =t/3+L/6 .
\]
This proves \eqref{eq:strong}.

Finally, for any proper grouping into at least two blocks, every spectral point pulls back
under grouping to a profile in case 3. The grouped full bit is
equivalent to one full bit on the blocks by local copying and
deletion. Thus \eqref{eq:dual} gives the grouped conversions. With
one block a single local map suffices.
\end{proof}

\para{Exact tests on at most three sites.}
Normalize $H=1$. The maximum of $D-2R$ is $9/4$. Indeed, delete
one of two coincident leaves as above and apply the four-leaf bound
$D'-R'\le9/4$. The equilateral example now has three leaves at the hub.

The maximum of $2D-2R-T$ is $1/8$. With two sites the cut computation
gives at most zero. With three sites let $m,b,c$ count leaves at the
hub and the two other sites, respectively, with $b\ge c\ge1$. Let
$x,y$ be the respective hub distances and $z$ the opposite distance.
Exactly $mbc$ triples occupy all three sites and cost one. All others
cost half their perimeter. Thus
\[
  2D-2R-T=\tfrac12(D-4R)+mbc\bigl((x+y+z)/2-1\bigr).
\]
For $m\le1$ this is nonpositive since $z\le1$ and
$4R-D=b(b-1)x+c(c-1)y+bc(x+y-z)$. For $(m,b,c)=(2,2,1)$ it is
$y+3z-4\le0$. For $(3,1,1)$ it is $x+y+2z-3\le1/8$ by
\eqref{eq:zhou} with masses $(1,2,2)/5$. Equality holds at
$(x,y,z)=(5/8,5/8,15/16)$ on the minimum tripod with arms
$(5,15,15)/32$, whose full price is one by the formula for $J$.

%% file: verification.tex
\section*{Dependencies and verification}\markboth{Verification and references}{}
The tree minimum uses the finite-field obstruction \cite{Mcode}, the disk
and tripod comparisons \cite{M} and joint field extension \cite{E}.
It supplies the lower endpoints, the exposed profiles and the sharp
conversion obstructions. The geodesic obstruction, point gluing,
circular-cut theorem and four-site boundary are independent of this
construction. The sharp three-gap example uses a minimum tripod.

\para{Formal scope.}
Given the comparison laws, Lean checks the numerical implication in
Proposition~\ref{prop:uniform}. It also checks the collision residues,
Lemma~\ref{lem:genericgroup}, the projection count and the rank identities
in Lemma~\ref{lem:cover}. Given unital homomorphisms and the rank tests,
it constructs the monotone homomorphism on the generated subsemiring.
It proves \eqref{eq:polygon} given the edge and turning data, and
constructs the tips and terminal lengths in \S\ref{sec:four} under
the stated scalar conditions with $c>0$. The local proofs exclude
the external compression results, motion, the comparison laws,
spectral constructions, field transfer and applications.